\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The learnability boundary of the d = 1 quantum planted XOR tree and of the classical planted XOR},pdfauthor={Yan Ru Pei},pdfkeywords={monitored quantum circuits, quantum inference, learnability transition, planted XOR, Bayes non-optimality, branching random walk, travelling waves, density evolution}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\eu}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}

\newcommand{\hgt}{\operatorname{ht}}
\newcommand{\MSEM}{\mathrm{MSEM}}
\newcommand{\MSE}{\mathrm{MSE}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cA}{\mathcal A}
\newcommand{\Br}{\mathfrak B}
\newcommand{\oh}{\hat o}
\newcommand{\Lc}{\mathsf L}
\newcommand{\Rc}{\mathsf R}
\newcommand{\psicl}{\psi_{\mathrm{cl}}}
\newcommand{\mcl}{m_{\mathrm{cl}}}
\newcommand{\lcl}{\lambda_{\mathrm{cl}}}
\newcommand{\Pe}{\mathrm{P_e}}
\newcommand{\Pm}{\mathrm{P}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The learnability boundary of the \(d=1\) quantum planted XOR tree and of the classical planted XOR}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026 (version 3)}
\begin{document}
\maketitle
\begin{abstract}
Kim, von Keyserlingk and Lamacraft introduced the quantum planted XOR: a binary tree of Haar-random U(1)-symmetric two-qubit gates, in which one output of each gate is measured projectively and the other weakly, with Gaussian outcomes of strength \(\eps_*\). A student who is given the gates and all outcomes, but assumes the strength \(\eps\), infers the final qubit. For the qubit-only tree (qudit dimension \(d=1\)) they derived, by a travelling-wave linearisation, the boundary \(\eps_*^{c}(\eps)=\min_{0<\lambda\le1}[\lambda\eps+(2\lambda\eps)^{-1}\ln(3/(2+\lambda-\lambda^2))]\) of the phase in which the student's mean-squared error of the mean (MSEM) vanishes, and found that it is re-entrant. We prove this boundary. If \(\eps_*>\eps_*^{c}(\eps)\), then at depth \(t\) the MSEM, the mean-squared error and the student's variance of the final qubit are at most a constant times \(\exp(-2\lambda_c\eps(\eps_*-\eps_*^{c}(\eps))t)\), with \(\lambda_c\) the minimiser. If \(\eps_*<\eps_*^{c}(\eps)\), the MSEM and the mean-squared error are bounded away from zero uniformly in \(t\); on the Bayes-optimal line \(\eps=\eps_*\), where the MSEM equals the student's variance and the minimum mean-squared error, it is nonincreasing in \(t\) and converges to a positive limit. We also prove the shape of the boundary: it has a strict global minimum \(\sqrt{2\ln(4/3)}\) at the Bayes point \(\eps=\eps_*=\sqrt{2\ln(4/3)}\), decreases strictly before it, increases strictly after it towards \(\sqrt{2\ln(3/2)}\approx0.9005\), and behaves as \(0.2007175/\eps\) as \(\eps\to0\). Hence, for every \(\eps_*\) strictly between \(\sqrt{2\ln(4/3)}\) and \(\sqrt{2\ln(3/2)}\), there is a bounded open interval \((\eps_-,\eps_+)\) around the Bayes point such that every student with \(\eps\in(\eps_-,\eps_+)\) learns and every student with \(\eps\notin[\eps_-,\eps_+]\) fails: both under- and overconfident students fail. The proof reduces the \(d=1\) tree exactly to a recursion for the student's posterior odds driven by independent, identically distributed labels. The learnable side follows from fractional moments. The impossible side follows from a branching random walk along the paths whose off-path siblings are confidently correct, run on a window of heights chosen from the laws of the odds; it survives because the minimiser over \(\lambda\in(0,2)\) lies in \((0,1)\) for every \(\eps\). For the classical planted XOR studied by the same authors, whose predicted boundary is \(\min_{0<\lambda\le1}[\lambda\eps+\ln2/(2\lambda\eps)]\), we prove both sides off the boundary curve: above it the same three quantities decay exponentially in \(t\), and below it the MSEM and the mean-squared error are bounded away from zero uniformly in \(t\). For \(\eps_*<\sqrt{2\ln2}\) the lower bound holds for every \(\eps\) and follows from the minimum mean-squared error and the stability condition of Richardson, Shokrollahi and Urbanke for density evolution; for \(\eps<\sqrt{\ln2/2}\) it follows from an \(L^\alpha\) bound, \(1<\alpha<2\), on a polymer of paths thinned by confident siblings, and it covers students who fail although the Bayes-optimal student learns. We do not decide whether the MSEM tends to zero on the boundary curves themselves, nor, below them and away from the Bayes line, whether the MSEM converges or the student's variance stays bounded away from zero; for the classical tree, convergence on the Bayes line is open as well.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

\subsection{The model and the predicted boundary}

In monitored quantum dynamics, the ability of an observer to infer a property of the system from the measurement record can undergo a phase transition as the measurement strength varies: the learnability transition~\cite{bapgv}. Kim, von Keyserlingk and Lamacraft~\cite{kvkl} place such problems in a teacher--student framework for quantum inference and study them away from Bayes optimality: the student uses the functional form of the teacher's model, but with a measurement strength \(\eps\) that may differ from the true strength \(\eps_*\). One of their exactly analysed examples is the Haar-random U(1)-symmetric monitored quantum tree, or quantum planted XOR~\cite[Sec.~IX\,B and Fig.~7(b)]{kvkl}. We study it at qudit dimension \(d=1\), where every site carries a single qubit.

The tree has depth \(t\). Its \(2^t\) leaves carry qubits in a uniformly random computational basis state. Each internal node carries a two-qubit gate, drawn from the Haar measure on U(1)-symmetric unitaries, which acts on the qubits kept at its two children; one output is then measured projectively and discarded, and the other is measured weakly, with a Gaussian outcome of strength \(\eps_*\), and kept. At the root the kept qubit is measured in the computational basis, with result \(Z_*\). A student who is given all gates and all outcomes, but assumes the strength \(\eps\), computes a posterior for \(Z_*\). Its quality is measured by the mean-squared error of the posterior mean, \(\MSEM_t\), the mean-squared error of a posterior sample, \(\MSE_t\), and the student's posterior variance, \(\delta Z^2_t\) (Section~\ref{sec:model}). Inference is possible when \(\MSEM_t\to0\).

For \(\lambda\in(0,2)\) and \(\eps>0\) put
\begin{equation}\label{eq:gh}
g(\lambda):=\ln\frac{3}{2+\lambda-\lambda^2}=\ln3-\ln(1+\lambda)-\ln(2-\lambda),\qquad h(\lambda;\eps):=\lambda\eps+\frac{g(\lambda)}{2\lambda\eps},
\end{equation}
\begin{equation}\label{eq:psi}
\psi(\eps):=\min_{0<\lambda\le1}h(\lambda;\eps).
\end{equation}
As \(h(\lambda;\eps)\to+\infty\) when \(\lambda\downarrow0\), \(\psi(\eps)\) is the right-hand side of~\cite[Eq.~(102)]{kvkl}, the boundary \(\eps_*^{c}(\eps)\) of the \(d=1\) tree. Kim, von Keyserlingk and Lamacraft derived it by linearising the recursion of the posterior around confident posteriors and selecting the travelling wave that minimises the velocity, the method of Derrida and Spohn for directed polymers on trees~\cite{ds}, as used for monitored trees by Feng, Skinner and Nahum~\cite{fsn} (see~\cite[p.~20]{kvkl}). They predicted that above the boundary the MSE, the MSEM and \(\delta Z^2\) decay exponentially in \(t\), that below it they converge to non-zero values~\cite[p.~22]{kvkl}, and that the boundary is re-entrant~\cite[abstract and Fig.~8(b)]{kvkl}.

\subsection{Results}

Let \(o_t\) be the student's posterior odds of the wrong value of \(Z_*\) against the right one (Section~\ref{sec:model}).

\begin{theorem}\label{thm:main}
Fix \(\eps>0\) and \(\eps_*\ge0\), and use either leaf convention of Section~\ref{sec:model}.
\begin{enumerate}
\item[(a)] If \(\eps_*>\psi(\eps)\), let \(\lambda_c=\lambda_c(\eps)\in(0,1)\) be the minimiser in~\eqref{eq:psi}. For every \(t\ge0\),
\[
\MSEM_t,\ \MSE_t,\ \delta Z^2_t\ \le\ 4M_0\exp\bigl(-2\lambda_c\eps\,(\eps_*-\psi(\eps))\,t\bigr),
\]
where \(M_0=1\) if the leaves are not measured, as in~\cite[Fig.~7(b)]{kvkl}, and \(M_0=\exp(2\lambda_c\eps(\lambda_c\eps-\eps_*))\) if they are weakly measured.
\item[(b)] If \(\eps_*<\psi(\eps)\), there are \(c\in(0,1]\) and \(\rho'>0\), depending only on \(\eps\), \(\eps_*\) and the leaf convention, such that
\[
\PP(o_t\ge c)\ge\rho'\quad\text{for every }t\ge0,\qquad\PP(o_t\le1/c)\ge\rho'\quad\text{for every }t\ge1 .
\]
In particular, \(\MSE_t\ge\MSEM_t\ge4\rho'(c/(1+c))^2\) for every \(t\ge0\), so \(\inf_t\MSEM_t>0\) and \(\inf_t\MSE_t>0\).
\item[(c)] For every \(\eps_*\ge0\), the minimum mean-squared error \(\mathrm{MMSE}_t\) of \(Z_*\) given the gates and outcomes (Section~\ref{sec:model}) is nonincreasing in \(t\). If \(\eps=\eps_*\), then \(\MSEM_t=\delta Z^2_t=\MSE_t/2=\mathrm{MMSE}_t\) for every \(t\ge0\); hence these quantities converge as \(t\to\infty\), and the limit is positive if \(\eps_*<\psi(\eps_*)\), that is, if \(\eps_*<\sqrt{2\ln(4/3)}\) (Theorem~\ref{thm:curve}(iii)).
\end{enumerate}
\end{theorem}

So the phase in which inference is possible is exactly \(\{\eps_*>\psi(\eps)\}\), up to the boundary itself. Below the boundary the student fails at every depth, with a probability bounded below uniformly in the depth: with probability at least \(\rho'\) she is not confident of the right value (\(o_t\ge c\)), and with probability at least \(\rho'\) she is not confident of the wrong value either (\(o_t\le1/c\)). Part~(c) proves, on the Bayes line, the prediction of~\cite[p.~22]{kvkl} that below the boundary these quantities converge to non-zero values; off the Bayes line, part~(b) proves that the MSEM and the MSE stay bounded away from zero, but not that they converge.

\begin{theorem}\label{thm:curve}
Let \(\eps_B:=\sqrt{2\ln(4/3)}=0.7585276164\ldots\), \(\eps_\infty:=\sqrt{2\ln(3/2)}=0.9005166385\ldots\), and let \(\lambda_0=0.9167530535\ldots\) be the unique zero in \((0,2)\) of \(\lambda g'(\lambda)-g(\lambda)\).
\begin{enumerate}
\item[(i)] For each \(\eps>0\), \(h(\cdot\,;\eps)\) has exactly one critical point \(\lambda_c(\eps)\) in \((0,2)\). It is the minimiser of \(h(\cdot\,;\eps)\) on \((0,2)\) and on \((0,1]\), and \(0<\lambda_c(\eps)<\lambda_0<1\). The map \(\eps\mapsto\lambda_c(\eps)\) is real-analytic and strictly decreasing, \(\lambda_c(\eps)<\sqrt{\ln(3/2)/2}\,/\eps\), and \(\lambda_c(\eps)\to\lambda_0\) as \(\eps\to0\).
\item[(ii)] \(\psi\) is real-analytic on \((0,\infty)\), strictly decreasing on \((0,\eps_B]\) and strictly increasing on \([\eps_B,\infty)\).
\item[(iii)] \(\psi(\eps)\ge\eps_B\), with equality only at \(\eps=\eps_B\), where \(\lambda_c(\eps_B)=1/2\). Moreover \(\psi(\eps)>\eps\) for \(\eps<\eps_B\) and \(\psi(\eps)<\eps\) for \(\eps>\eps_B\).
\item[(iv)] For \(\eps\ge\eps_\infty/2\), \(\eps_\infty-1/(4\eps)\le\psi(\eps)<\eps_\infty\). Hence \(\psi(\eps)\uparrow\eps_\infty\) as \(\eps\to\infty\).
\item[(v)] For every \(\eps>0\), \(c_0\le\eps\,\psi(\eps)\le c_0+\lambda_0\eps^2\), where \(c_0:=g(\lambda_0)/(2\lambda_0)=0.2007174604\ldots\).
\end{enumerate}
\end{theorem}

Part~(iii) is the Bayes point of~\cite[Eq.~(103)]{kvkl}, and part~(v) gives the constant \(0.200717\) of~\cite[p.~22]{kvkl}. Part~(iii) also agrees with the theorem of~\cite[Sec.~X, p.~22]{kvkl} that the boundary for the MSEM cannot pass below its value on the Bayes-optimal line \(\eps=\eps_*\).

\begin{corollary}[Re-entrance]\label{cor:reentrance}
Let \(\eps_*\in(\eps_B,\eps_\infty)\). There are \(0<\eps_-<\eps_B<\eps_+<\infty\) such that \(\psi(\eps)<\eps_*\) exactly for \(\eps\in(\eps_-,\eps_+)\). Hence the student learns in the sense of Theorem~\ref{thm:main}(a) for every \(\eps\in(\eps_-,\eps_+)\), which includes the Bayes-optimal student \(\eps=\eps_*\), and does not learn in the sense of Theorem~\ref{thm:main}(b) for every \(\eps\in(0,\eps_-)\cup(\eps_+,\infty)\): sufficiently under- and overconfident students both fail. If \(\eps_*\ge\eps_\infty\), then \(\{\eps:\psi(\eps)<\eps_*\}=(\eps_-,\infty)\) for some \(\eps_->0\); if \(\eps_*<\eps_B\), this set is empty and no student learns.
\end{corollary}

For example, \(\eps_*=0.8\) gives \((\eps_-,\eps_+)=(0.44938760\ldots,1.79268514\ldots)\). Table~\ref{tab:values} lists \(\lambda_c\) and \(\psi\) at some \(\eps\).

\subsection{The classical planted XOR}\label{sec:introclassical}

Kim, von Keyserlingk and Lamacraft also study a classical planted XOR~\cite[Sec.~IX\,A]{kvkl}. The leaves of \(\cT_t\) carry independent uniform bits, every internal node carries the XOR of the bits of its two children, and every bit, the leaves included, is observed through a Gaussian channel of strength \(\eps_*\); a student who assumes the strength \(\eps\) infers the bit at the root (Section~\ref{sec:clmodel}). Her posterior odds \(o_t\), wrong against right, and \(\MSEM_t\), \(\MSE_t\) and \(\delta Z^2_t\) are defined as in Section~\ref{sec:model}. For \(\eps>0\) put
\begin{equation}\label{eq:psicl}
\psicl(\eps):=\min_{0<\lambda\le1}\Bigl[\lambda\eps+\frac{\ln2}{2\lambda\eps}\Bigr]=\begin{cases}\eps+\dfrac{\ln2}{2\eps},&\eps<\sqrt{\ln2/2},\\[6pt]\sqrt{2\ln2},&\eps\ge\sqrt{\ln2/2},\end{cases}
\end{equation}
with minimiser \(\lcl(\eps):=\min(1,\sqrt{\ln2/2}\,/\eps)\) (Section~\ref{sec:clproofs}). This is the boundary derived in~\cite[Eqs.~(86)--(87)]{kvkl} for the classical planted XOR.

\begin{theorem}\label{thm:clA}
Let \(\eps>0\) and \(0\le\eps_*<\psicl(\eps)\). There are \(c\in(0,1)\) and \(\rho>0\), depending only on \(\eps\) and \(\eps_*\), such that
\[
\PP(o_t\ge c)\ge\rho\qquad\text{for every }t\ge0 .
\]
In particular, \(\MSE_t\ge\MSEM_t\ge4\rho(c/(1+c))^2\) for every \(t\ge0\). If \(\eps_*<\sqrt{2\ln2}\), then \(c\) and \(\rho\) can be chosen independent of \(\eps\).
\end{theorem}

\begin{theorem}\label{thm:clB}
Let \(\eps>0\) and \(\eps_*\ge0\).
\begin{enumerate}
\item[(a)] If \(\eps_*>\psicl(\eps)\), then for every \(t\ge0\),
\[
\MSEM_t,\ \MSE_t,\ \delta Z^2_t\ \le\ 2\exp\bigl(-2\lcl\eps\,(\eps_*-\psicl(\eps))\,(t+1)\bigr).
\]
\item[(b)] If \(\eps_*<\psicl(\eps)\), then \(\inf_t\MSEM_t>0\) and \(\inf_t\MSE_t>0\).
\end{enumerate}
\end{theorem}

So the phase of the classical planted XOR in which inference is possible is \(\{\eps_*>\psicl(\eps)\}\), up to the curve \(\eps_*=\psicl(\eps)\) itself, which is left open. Part~(a) is the fractional-moment bound of Section~\ref{sec:learnable}; the second version of this paper proved it in a remark and left the other side open. Theorem~\ref{thm:clA} closes that side by two arguments. If \(\eps_*<\sqrt{2\ln2}\), it holds for every \(\eps\): every student has \(\MSEM_t\ge\mathrm{MMSE}_t\), and at \(\eps=\eps_*\) the law of the log-likelihood ratio of the root follows density evolution for the \((2,3)\)-regular ensemble of low-density parity-check codes, so the necessity part of the stability condition of Richardson, Shokrollahi and Urbanke~\cite[Thm.~5]{rsu} keeps its error probability, and hence \(\mathrm{MMSE}_t\), bounded away from zero. This does not reach the region
\[
W:=\bigl\{(\eps,\eps_*):\ \eps<\sqrt{\ln2/2},\ \sqrt{2\ln2}\le\eps_*<\eps+\ln2/(2\eps)\bigr\}.
\]
There the Bayes-optimal student with the same \(\eps_*\) learns if \(\eps_*>\sqrt{2\ln2}\), by part~(a) at \(\eps=\eps_*\), so that \(\mathrm{MMSE}_t\to0\); and if \(\eps_*=\sqrt{2\ln2}\) she lies on the curve, where the stability condition does not apply. On \(W\), and on all of \(\{\eps<\sqrt{\ln2/2},\ 0<\eps_*<\psicl(\eps)\}\), Section~\ref{sec:polymer} proves Theorem~\ref{thm:clA} by a second argument. The students in \(W\) are underconfident, \(\eps<\eps_*\); for \(\eps_*>\sqrt{2\ln2}\) they fail although the Bayes-optimal student learns.

\subsection{What is not proved}\label{sec:notproved}

\begin{itemize}
\item Below the boundary of the quantum tree and off the Bayes line we do not prove that \(\MSEM_t\) or \(\MSE_t\) converges.
\item On the boundary \(\eps_*=\psi(\eps)\) we do not know whether \(\MSEM_t\) tends to zero. The only boundary point on the Bayes line is \(\eps=\eps_*=\sqrt{2\ln(4/3)}\), where Theorem~\ref{thm:main}(c) gives convergence but not the value of the limit.
\item Below the boundary and off the Bayes line we prove no lower bound on the student's posterior variance \(\delta Z^2_t\). Theorem~\ref{thm:main}(b) puts mass at least \(\rho'\) on \(\{o_t\ge c\}\) and on \(\{o_t\le1/c\}\), but it does not exclude that the law of \(o_t\) splits into a confidently right and a confidently wrong part, which would make \(\delta Z^2_t\) small (Section~\ref{sec:variance}). The coincidence of the sharp and inference-possible phases discussed in~\cite[Sec.~X]{kvkl} is therefore proved on the learnable side and on the Bayes line only.
\item For the classical planted XOR, Theorem~\ref{thm:clB} leaves open the curve \(\eps_*=\psicl(\eps)\) itself. Below it we do not prove that \(\MSEM_t\) converges, on the Bayes line or off it, and off the Bayes line we prove no lower bound on \(\delta Z^2_t\): Theorem~\ref{thm:clA} bounds only the mass of \(\{o_t\ge c\}\) from below.
\end{itemize}

\subsection{Idea of the proof}

At \(d=1\) the only coherence a gate creates is between \(|01\rangle\) and \(|10\rangle\), and the projective measurement of one output removes it. Lemma~\ref{lem:reduction} turns this into an exact classical description: the teacher's kept qubits stay in computational basis states, the student's state is a product of diagonal one-qubit states, and the student's odds obey
\[
o_v=\eu^{\xi_v}\bigl(w_vo_{L(v)}+(1-w_v)o_{R(v)}\bigr)\quad\text{or}\quad o_v=\frac{\eu^{\xi_v}}{w_{c}(v)/o_{c(v)}+(1-w_{c}(v))\,o_{s(v)}},
\]
according to whether the true bits of the two children of \(v\) agree or not. A flip symmetry shows that the labels driving this recursion are independent and identically distributed over the tree and independent of the true root bit. The learnable side then follows from fractional moments (Proposition~\ref{prop:moments}): \(\E o_{t+1}^{\lambda}\le m(\lambda)\,\E o_t^{\lambda}\) with \(\ln m(\lambda)=2\lambda\eps(h(\lambda;\eps)-\eps_*)\).

The impossible side (Section~\ref{sec:impossible}) uses paths on which the off-path child \(s(v)\) in the second case of the recursion is confidently correct, \(o_{s(v)}\le\delta\). Along such paths \(o\) at the top is bounded below by a product of explicit weights, and after an independent thinning these paths form a Galton--Watson branching random walk whose intensity transform \(\tilde m\) is a small perturbation of \(m\), provided \(\PP(o_n\le\delta)\ge1-\eta\) at every height \(n\) that the paths cross. The decisive input is that, below the boundary, \(m(\theta)>1\) for every \(\theta>0\) and not only for \(\theta\in(0,1]\): the minimiser of \(h(\cdot\,;\eps)\) over \((0,2)\) lies in \((0,\lambda_0)\subset(0,1)\) (Theorem~\ref{thm:curve}(i)), and \(m=+\infty\) for \(\theta\ge2\). A branching random walk with \(\inf_\theta\tilde m(\theta)>1\) has, with positive probability, a path that stays above a fixed level and ends above \(0\) (Lemma~\ref{lem:barrier}); along it the root odds stay bounded below in terms of the odds at the bottom of the path. To make this uniform in the depth \(t\), call a height \(n\) bad if \(\PP(o_n>\delta)>\eta\). At a bad height the odds exceed \(\delta\) with probability more than \(\eta\), so a bad height is already a height at which the student fails; and one step of the first case above a bad height, the odds are not small with probability more than \(\eta/4\). So for a depth \(t\) that is not bad we run the branching random walk on the window of heights from just above the last bad height below \(t\) up to \(t\): every height in it satisfies the sibling condition, and the odds at its bottom are not small with a probability bounded below uniformly in \(t\). On the Bayes line, part~(c) follows from the monotonicity of the minimum mean-squared error under a coupling of the trees of depths \(t\) and \(t+1\). Theorem~\ref{thm:curve} is calculus.

In the classical planted XOR the odds obey \(o_v=\eu^{\xi_v}(o_{L(v)}+o_{R(v)})/(1+o_{L(v)}o_{R(v)})\), again with independent, identically distributed labels \(\xi_v\) (Lemma~\ref{lem:clmodel}). For \(\eps_*<\sqrt{2\ln2}\), Theorem~\ref{thm:clA} follows from \(\MSEM_t\ge\mathrm{MMSE}_t\) and density evolution, as described in Section~\ref{sec:introclassical}; see Section~\ref{sec:de}. For \(\eps<\sqrt{\ln2/2}\), the method of Section~\ref{sec:impossible} does not transfer (Remark~\ref{rem:clcompare}), and Section~\ref{sec:polymer} replaces it by a polymer of paths in which each path child is counted only when its sibling is confident, \(o\le\tau\). Truncated at \(1\), its weight bounds \(\min(o,1)\) at the top from below. Both children of a node can be path children, and the condition for each sits in the subtree of the other, so the moments factor. The first moment grows at each height by a factor close to \(\mcl(1)=2\E\,\eu^{\xi}\), which exceeds \(1\) below the curve. An \(L^\alpha\) bound with \(1<\alpha<2\), available because \(\eps<\sqrt{\ln2/2}\), shows that once the weights at the bottom are scaled so that the first moment at the top is a suitable small constant, the truncation loses at most half of it. The bad heights of Section~\ref{sec:impossible}, now defined with \(\tau\), make the bound uniform in \(t\).

Section~\ref{sec:model} sets up the model and proves the reduction. Section~\ref{sec:learnable} proves Theorem~\ref{thm:main}(a), Section~\ref{sec:impossible} proves Theorem~\ref{thm:main}(b) and~(c), Section~\ref{sec:curve} proves Theorem~\ref{thm:curve} and Corollary~\ref{cor:reentrance}, and Section~\ref{sec:classical} proves Theorems~\ref{thm:clA} and~\ref{thm:clB}. Section~\ref{sec:remarks} collects remarks on the student's variance below the boundary and the numerical checks. Compared with the second version of this paper, Section~\ref{sec:introclassical}, Theorems~\ref{thm:clA} and~\ref{thm:clB} and Section~\ref{sec:classical} are new; the remark of the second version on the classical planted XOR is replaced by Theorem~\ref{thm:clB}(a) and Remark~\ref{rem:clcompare}. Compared with the first version, Theorem~\ref{thm:main}(b) is strengthened from \(\limsup_t\PP(o_t\ge c)>0\) to a bound uniform in \(t\), and Theorem~\ref{thm:main}(c) is new.

\section{The model and its exact classical reduction}\label{sec:model}

\subsection{The model}

We use the definitions of~\cite{kvkl} (arXiv:2504.08888v1; equation, figure and page numbers refer to that version) at qudit dimension \(d=1\), with unit measurement width \(\sigma=\sigma_*=1\) as in~\cite[Eqs.~(97), (99)]{kvkl}.

\emph{Tree.} \(\cT_t\) is the complete binary tree of depth \(t\) (\(N\) in~\cite[Fig.~7]{kvkl}). The height \(\hgt(v)\) of a node is its distance to the leaves: leaves have height \(0\) and the root has height \(t\). An internal node \(v\) has a left child \(L(v)\) and a right child \(R(v)\).

\emph{Gates.} A U(1)-symmetric two-qubit gate has the block form \(u^{(2)}\oplus u^{(1)}\oplus u^{(0)}\) on the sectors with two, one and no particles~\cite[Eq.~(26)]{kvkl}; at \(d=1\) the outer blocks are phases and \(u^{(1)}\) is a \(2\times2\) unitary on \(\operatorname{span}\{|01\rangle,|10\rangle\}\). Each internal node \(v\) carries a gate \(U_v\), drawn from the Haar measure of this group, independently over the nodes. We write \(|x\,x'\rangle\) for the state with left qubit \(x\) and right qubit \(x'\), and
\[
w_v:=|\langle01|U_v|01\rangle|^2,\qquad\text{so that}\qquad|\langle10|U_v|10\rangle|^2=w_v,\quad|\langle10|U_v|01\rangle|^2=|\langle01|U_v|10\rangle|^2=1-w_v.
\]
The first column of a Haar unitary in \(\mathrm U(2)\) is uniform on the unit sphere of \(\mathbb C^2\), so \(w_v\) is uniform on \([0,1]\), in agreement with \(\langle|u|^{2n}\rangle=1/(1+n)\) used in~\cite[p.~22]{kvkl}.

\emph{Measurements.} A weak measurement of strength \(\eps\) on a qubit applies the operator~\cite[Eq.~(28)]{kvkl}
\[
Q(y)=(2\pi)^{-1/4}\exp\bigl[-(y-\eps\hat Z)^2/4\bigr],\qquad y\in\R .
\]
On a computational basis state with \(\hat Z=s\in\{\pm1\}\) the outcome density is
\[
Q(y)^2=(2\pi)^{-1/2}\exp\bigl(-(y-\eps s)^2/2\bigr),
\]
that is, \(y=\eps s+\eta\) with \(\eta\) standard Gaussian. For \(x\in\{0,1\}\) we write \(s_x:=2x-1\) and \(\bar x:=1-x\).

\emph{Teacher.} The teacher prepares the leaf qubits in a uniformly random computational basis state~\cite[Eq.~(75)]{kvkl}. At each internal node \(v\), in order of increasing height, \(U_v\) acts on the qubit kept at \(L(v)\) (left input) and the qubit kept at \(R(v)\) (right input); the right output is measured projectively in the computational basis, with outcome \(b'_v\), and discarded, and the left output is measured weakly with strength \(\eps_*\), with outcome \(y_v\), and kept as the qubit of \(v\)~\cite[Eqs.~(94)--(95), p.~21]{kvkl}. Finally the teacher measures the qubit kept at the root in the computational basis and obtains \(Z_*\)~\cite[p.~18]{kvkl}. There are two leaf conventions. In the \emph{unobserved} convention, used in~\cite[Fig.~7(b)]{kvkl}, the leaves are not measured. In the \emph{observed} convention every leaf qubit is first measured weakly with strength \(\eps_*\), as every bit is observed in the classical model~\cite[Sec.~IX\,A]{kvkl}.

\emph{Student.} The student is given all gates and all outcomes and runs the same sequence of operations, with \(\eps\) in place of \(\eps_*\) and conditioned on the given outcomes~\cite[Eq.~(94)]{kvkl}, starting from the maximally mixed state, the average of the teacher's initial ensemble: the student uses the teacher's model with possibly different parameters~\cite[p.~5]{kvkl}. The student's posterior of the root qubit is read off the resulting normalised state~\cite[Eq.~(16)]{kvkl}.

\emph{Order parameters.} By Lemma~\ref{lem:reduction}(i) below, the teacher's qubit kept at a node \(v\) is in a computational basis state \(|x^*_v\rangle\), and \(Z_*=s^*_{\mathrm{root}}\) with \(s^*_v:=s_{x^*_v}\). Let \(p_t\in(0,1)\) be the student's posterior probability of the wrong value \(-Z_*\), and \(o_t:=p_t/(1-p_t)\) the posterior odds, wrong against right. The posterior mean of \(Z\) is \(Z_*(1-2p_t)\), so the definitions~\cite[Eqs.~(76), (77), (79)--(80); see also Eq.~(9)]{kvkl} read
\begin{equation}\label{eq:order}
\MSE_t=4\E[p_t],\qquad\MSEM_t=4\E[p_t^2],\qquad\delta Z^2_t=4\E[p_t(1-p_t)],
\end{equation}
the expectation being over all randomness. As \(p_t\in(0,1)\), \(\MSEM_t\to0\) if and only if \(o_t\to0\) in probability. Let \(\mathcal R_t\) be the \(\sigma\)-algebra generated by the record: the gates \(U_v\) and the outcomes \(b'_v,y_v\) of the internal nodes of \(\cT_t\) and, in the observed convention, the outcomes of the leaves. The student's posterior mean \(Z_*(1-2p_t)\) is \(\mathcal R_t\)-measurable, and \(\MSEM_t=\E[(Z_*-Z_*(1-2p_t))^2]\). The minimum mean-squared error
\[
\mathrm{MMSE}_t:=\E\bigl[(Z_*-\E[Z_*\mid\mathcal R_t])^2\bigr]=\E\bigl[\operatorname{Var}(Z_*\mid\mathcal R_t)\bigr]
\]
does not involve \(\eps\), and \(\MSEM_t\ge\mathrm{MMSE}_t\) for every \(\eps\), because \(\E[Z_*\mid\mathcal R_t]\) is the orthogonal projection of \(Z_*\) on the \(\mathcal R_t\)-measurable square-integrable variables.

\begin{remark}[Which output is kept]\label{rem:swap}
In~\cite[Fig.~7(b)]{kvkl} the kept output is the left one at some gates and the right one at others, while~\cite[Eq.~(94)]{kvkl} keeps the left one. Both describe the same model. Keeping the right output of \(U\) and measuring its left output is the same as keeping the left output of \(\mathrm{SWAP}\cdot U\) and measuring its right output, where \(\mathrm{SWAP}\) exchanges the two qubits. Since \(\mathrm{SWAP}=1\oplus\sigma_x\oplus1\) is itself U(1)-symmetric, \(\mathrm{SWAP}\cdot U_v\) has the same Haar law as \(U_v\), independently of all other gates, and the student knows it whenever she knows \(U_v\). Hence the joint law of the teacher's bits, all outcomes and the student's posteriors does not depend on which outputs are kept, and we keep the left output throughout. (The parameter \(w\) of \(\mathrm{SWAP}\cdot U_v\) is \(1-w_v\).)
\end{remark}

\subsection{The exact reduction}

\begin{lemma}\label{lem:reduction}
Consider \(\cT_t\) with either leaf convention.
\begin{enumerate}
\item[(i)] (Teacher.) After every gate the teacher's kept qubits are in a computational basis state. At an internal node \(v\) with input bits \((a,c):=(x^*_{L(v)},x^*_{R(v)})\): if \(a=c\), then \(b'_v=a\) with probability one; if \(a\ne c\), then \(b'_v=c\) with probability \(w_v\) and \(b'_v=a\) with probability \(1-w_v\), conditionally on everything before. In both cases \(x^*_v=a\oplus c\oplus b'_v\), and \(y_v=\eps_*s^*_v+\eta_v\), where \(\eta_v\) is standard Gaussian and independent of the leaf bits, the gates, the other \(\eta\)'s and the draws of the outcomes \(b'\).
\item[(ii)] (Student.) After every gate the student's state of the kept qubits is a product of diagonal one-qubit states. If \(q_v(x)\) denotes the weight of \(x\in\{0,1\}\) in the state at \(v\), then \(q_v(x)\propto\eu^{\eps s_xy_v}r_v(x)\), where, with \(b'=b'_v\), \(L=L(v)\), \(R=R(v)\),
\[
r_v(b')=q_L(b')\,q_R(b'),\qquad r_v(\bar b')=w_v\,q_L(\bar b')\,q_R(b')+(1-w_v)\,q_L(b')\,q_R(\bar b').
\]
At the leaves \(q_v\equiv1/2\) (unobserved) or \(q_v(x)\propto\eu^{\eps s_xy_v}\) (observed). This is the forward recursion of the classical model in~(i) with strength \(\eps\) in place of \(\eps_*\).
\item[(iii)] (Odds.) Let \(o_v:=q_v(\bar x^*_v)/q_v(x^*_v)\), and let \(C_v:=1\) if \(a=c\) and \(C_v:=2\) if \(a\ne c\). If \(C_v=2\), let the carrier \(c(v)\) be the child whose true bit equals \(x^*_v\) \((=\bar b'_v)\), let \(s(v)\) be the other child, let \(D_v\in\{\Lc,\Rc\}\) record whether \(c(v)\) is the left or the right child, and put \(w_c(v):=w_v\) if \(D_v=\Lc\) and \(w_c(v):=1-w_v\) if \(D_v=\Rc\). If \(C_v=1\), put \(D_v:=\Lc\). Let \(\eta'_v:=-s^*_v\eta_v\) and \(\xi_v:=2\eps(\eta'_v-\eps_*)\). Then
\begin{equation}\label{eq:recursion}
o_v=\begin{cases}\eu^{\xi_v}\bigl(w_v\,o_{L(v)}+(1-w_v)\,o_{R(v)}\bigr),&C_v=1,\\[4pt]
\dfrac{\eu^{\xi_v}}{w_c(v)/o_{c(v)}+(1-w_c(v))\,o_{s(v)}},&C_v=2,\end{cases}
\end{equation}
and \(o_v=1\) (unobserved) or \(o_v=\eu^{\xi_v}\) (observed) at the leaves.
\item[(iv)] (Labels.) Let \(\nu\) be the law of a quadruple \((C,w,D,\eta')\) in which \(C\) is uniform on \(\{1,2\}\); \(w\) is uniform on \([0,1]\) and independent of \(C\); \(D=\Lc\) if \(C=1\), and, given \(C=2\) and \(w\), \(D=\Lc\) with probability \(w\); and \(\eta'\) is standard Gaussian and independent of \((C,w,D)\). Then the labels \(\Gamma_v:=(C_v,w_v,D_v,\eta'_v)\) of the internal nodes, together with the leaf labels \(\eta'_v\) in the observed convention, are independent; \(\Gamma_v\sim\nu\) and \(\eta'_v\sim N(0,1)\); and the whole family is independent of \(x^*_{\mathrm{root}}\), which is uniform on \(\{0,1\}\). Consequently \(o_t=o_{\mathrm{root}}\) is a fixed measurable function of these independent labels, and for every node \(v\), \(o_v\) is a function of the labels in the subtree of \(v\) and has the law of \(o_{\hgt(v)}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose that before the gate at \(v\) the teacher's kept qubits are in a computational basis state, with bit \(a\) at \(L(v)\) and \(c\) at \(R(v)\); this holds at the start, and weak measurements preserve it since \(Q(y)\) is diagonal. If \(a=c\), then \(U_v|aa\rangle\) is a phase times \(|aa\rangle\), so \(b'_v=a\) with probability one and the kept qubit is \(|a\rangle\). If \((a,c)=(0,1)\), then \(U_v|01\rangle=\langle01|U_v|01\rangle|01\rangle+\langle10|U_v|01\rangle|10\rangle\): the outcome \(b'_v=1=c\) has probability \(w_v\) and leaves \(|01\rangle\), with kept bit \(0\), and \(b'_v=0=a\) has probability \(1-w_v\) and leaves \(|10\rangle\), with kept bit \(1\). The case \((a,c)=(1,0)\) is the same with \(U_v|10\rangle=\langle01|U_v|10\rangle|01\rangle+\langle10|U_v|10\rangle|10\rangle\), where \(b'_v=0=c\) has probability \(w_v\). In all cases the kept bit is \(a\oplus c\oplus b'_v\) and the kept qubit is in a basis state, and the weak measurement returns \(y_v=\eps_*s^*_v+\eta_v\) with a fresh Gaussian \(\eta_v\) and leaves the state unchanged. Induction over the heights proves~(i).

(ii) Suppose the student's state is a product of diagonal one-qubit states, with the state \(\rho_L\) at \(L(v)\) of weights \(q_L(x)\), and similarly \(\rho_R\) at \(R(v)\); this holds at the start (the maximally mixed state, possibly followed by diagonal weak measurements of the leaves). \(U_v\) maps each particle-number sector to itself, so \(U_v(\rho_L\otimes\rho_R)U_v^\dagger\) is block diagonal, with the blocks \(q_L(0)q_R(0)|00\rangle\langle00|\), \(q_L(1)q_R(1)|11\rangle\langle11|\) and a \(2\times2\) block on \(\operatorname{span}\{|01\rangle,|10\rangle\}\). Projecting the right qubit on \(|b'\rangle\) keeps \(q_L(b')q_R(b')|b'b'\rangle\langle b'b'|\) and, of the \(2\times2\) block, only its diagonal entry at \(|\bar b'b'\rangle\), which equals
\[
|\langle\bar b'b'|U_v|\bar b'b'\rangle|^2\,q_L(\bar b')q_R(b')+|\langle\bar b'b'|U_v|b'\bar b'\rangle|^2\,q_L(b')q_R(\bar b')=w_v\,q_L(\bar b')q_R(b')+(1-w_v)\,q_L(b')q_R(\bar b').
\]
So the projected state is \(\sum_xr_v(x)|x\,b'\rangle\langle x\,b'|\), tensored with the untouched kept qubits. The weak measurement multiplies the weight of \(x\) by \((2\pi)^{-1/2}\exp(-(y_v-\eps s_x)^2/2)\propto\eu^{\eps s_xy_v}\), and the right qubit is discarded; so the state is again a product of diagonal states, with \(q_v(x)\propto\eu^{\eps s_xy_v}r_v(x)\). By~(i), \(r_v(x)=\sum_{a,c}q_L(a)q_R(c)\,\PP(b'\mid a,c,w_v)\,\one[x=a\oplus c\oplus b']\), and \(\eu^{\eps s_xy}\) is proportional to the density of \(y\) given \(x\) at strength \(\eps\); this is the forward recursion of the classical model.

(iii) Write \(o_L,o_R\) for \(o_{L(v)},o_{R(v)}\), \(w=w_v\), \(\xi=\xi_v\). Since \(y_v=\eps_*s^*_v+\eta_v\), the measurement factor contributes \(\eu^{\eps(s_{\bar x^*_v}-s_{x^*_v})y_v}=\eu^{-2\eps s^*_vy_v}=\eu^{-2\eps\eps_*-2\eps s^*_v\eta_v}=\eu^{\xi}\) to the odds. If \(a=c\), then \(b'=a=x^*_v\) and both children have true bit \(a\), so
\[
o_v=\eu^{\xi}\,\frac{w\,q_L(\bar a)q_R(a)+(1-w)\,q_L(a)q_R(\bar a)}{q_L(a)q_R(a)}=\eu^{\xi}\bigl(wo_L+(1-w)o_R\bigr).
\]
If \(a\ne c\), then \(x^*_v=\bar b'\). If \(b'=c\), the carrier is \(L(v)\) and \(w_c(v)=w\); with ``right'' and ``wrong'' referring to the true bits of the children, \(r_v(x^*_v)=w\,q_L(\mathrm{right})q_R(\mathrm{right})+(1-w)\,q_L(\mathrm{wrong})q_R(\mathrm{wrong})\) and \(r_v(\bar x^*_v)=q_L(\mathrm{wrong})q_R(\mathrm{right})\), so
\[
o_v=\frac{\eu^{\xi}o_L}{w+(1-w)\,o_Lo_R}=\frac{\eu^{\xi}}{w/o_L+(1-w)\,o_R}.
\]
If \(b'=a\), the carrier is \(R(v)\) and \(w_c(v)=1-w\); now \(r_v(x^*_v)=w\,q_L(\mathrm{wrong})q_R(\mathrm{wrong})+(1-w)\,q_L(\mathrm{right})q_R(\mathrm{right})\) and \(r_v(\bar x^*_v)=q_L(\mathrm{right})q_R(\mathrm{wrong})\), so \(o_v=\eu^{\xi}o_R/(w\,o_Lo_R+1-w)=\eu^{\xi}/((1-w)/o_R+w\,o_L)\). This is~\eqref{eq:recursion}. At the leaves the prior odds are \(1\), multiplied by \(\eu^{\xi_v}\) in the observed convention.

(iv) Induction on the depth. Depth \(0\): the tree is a leaf with uniform bit \(x^*\); in the observed convention \(\eta'=-s^*\eta\) with \(\eta\) standard Gaussian and independent of \(x^*\), so \(\eta'\sim N(0,1)\) and \(\eta'\) is independent of \(x^*\). Step: let \(r\) be the root of \(\cT_t\). The two subtrees of depth \(t-1\) are driven by disjoint, independent randomness, so by the induction hypothesis \(x^*_{L(r)}\), \(x^*_{R(r)}\) and the label families \(\Gamma^L,\Gamma^R\) of the two subtrees are independent, with \(x^*_{L(r)},x^*_{R(r)}\) uniform. The gate at \(r\) uses fresh randomness: \(U_r\), the draw of \(b'_r\) and \(\eta_r\). Hence, conditionally on \((\Gamma^L,\Gamma^R)\), the tuple \((a,c,b',w,\eta):=(x^*_{L(r)},x^*_{R(r)},b'_r,w_r,\eta_r)\) has the law \(\tfrac14\,\PP(b'\mid a,c,w)\,\one_{[0,1]}(w)\,dw\,\varphi(\eta)\,d\eta\), with \(\varphi\) the standard Gaussian density, which does not depend on \((\Gamma^L,\Gamma^R)\). The involution \(F:(a,c,b',w,\eta)\mapsto(\bar a,\bar c,\bar b',w,-\eta)\) preserves this law, because \(\PP(\bar b'\mid\bar a,\bar c,w)=\PP(b'\mid a,c,w)\) by~(i). It fixes \(C_r\), \(w_r\) and \(D_r\), which are defined by equalities between bits that \(F\) flips together; it fixes \(\eta'_r=-s^*_r\eta_r\), since both factors change sign; and it flips \(x^*_r=a\oplus c\oplus b'\). Hence, conditionally on \((\Gamma^L,\Gamma^R)\), \(x^*_r\) is uniform and independent of \(\Gamma_r\). The conditional law of \(\Gamma_r\) is \(\nu\): \(C_r=1+\one[a\ne c]\) is uniform and independent of \(w\); given \(C_r=2\), \(D_r=\Lc\) if and only if \(b'=c\), which has probability \(w\) by~(i); and \(\eta'_r=-s^*_r\eta_r\) is standard Gaussian and independent of \((a,c,b',w)\), since \(\eta_r\) is. So \((x^*_r,\Gamma_r)\) has the law \(\mathrm{Unif}\{0,1\}\otimes\nu\) and is independent of \((\Gamma^L,\Gamma^R)\), which proves the claim at depth \(t\). The last sentence follows from~(iii) by induction over the heights, since the recursion at \(v\) uses only \(o_{L(v)}\), \(o_{R(v)}\) and \(\Gamma_v\); and \(o_v\) is positive and finite almost surely.
\end{proof}

\begin{remark}\label{rem:hmm}
Lemma~\ref{lem:reduction} is consistent with the statement in~\cite[p.~18]{kvkl} that for a general local qudit dimension \(d<\infty\) and revealed unitaries the inference problem on the tree is not reducible to a classical hidden Markov model: at \(d=1\) there is no qudit to carry coherence, and the only coherence a gate creates, between \(|01\rangle\) and \(|10\rangle\), is removed by the projective measurement of one output.
\end{remark}

\begin{lemma}\label{lem:labels}
Let \((C,w,D,\eta')\sim\nu\), \(\xi:=2\eps(\eta'-\eps_*)\), and let \(w_c:=w\) if \(D=\Lc\) and \(w_c:=1-w\) if \(D=\Rc\). Then \(\E\,\eu^{\theta\xi}=\eu^{2\theta\eps(\theta\eps-\eps_*)}\) for \(\theta\in\R\); \(\E\,w^\theta=\E\,(1-w)^\theta=1/(1+\theta)\) for \(\theta>-1\); conditionally on \(C=2\), \(\PP(D=\Lc,\,w_c\in dv)=\PP(D=\Rc,\,w_c\in dv)=v\,dv\) on \([0,1]\), so that \(w_c\) has density \(2v\), is independent of \(D\), and \(\E[w_c^{-\theta}\mid C=2]=2/(2-\theta)\) for \(\theta<2\) and \(=+\infty\) for \(\theta\ge2\).
\end{lemma}

\begin{proof}
The first two claims are the Gaussian moment generating function and the moments of the uniform law. Given \(C=2\), \(\PP(D=\Lc,\,w\in dv)=v\,dv\) with \(w_c=v\), and \(\PP(D=\Rc,\,w\in du)=(1-u)\,du\) with \(w_c=1-u\).
\end{proof}

For \(\theta\in[0,2)\) define
\begin{equation}\label{eq:m}
m(\theta):=\eu^{2\theta\eps(\theta\eps-\eps_*)}\Bigl[\frac1{1+\theta}+\frac1{2-\theta}\Bigr]=\eu^{2\theta\eps(\theta\eps-\eps_*)}\,\frac{3}{(1+\theta)(2-\theta)},
\end{equation}
and \(m(\theta):=+\infty\) for \(\theta\ge2\). Then \(\ln m(\theta)=2\theta\eps\,(h(\theta;\eps)-\eps_*)\) for \(\theta\in(0,2)\). In the notation of~\cite[Eq.~(101)]{kvkl}, evaluated with \(\langle|u|^{2n}\rangle=1/(1+n)\), \(\ln m(\theta)=\theta\,v_{\eps,\eps_*}(\theta)\).

\section{The learnable side}\label{sec:learnable}

\begin{proposition}\label{prop:moments}
For \(\lambda\in(0,1]\) and \(t\ge0\), \(\E\,o_{t+1}^\lambda\le m(\lambda)\,\E\,o_t^\lambda\). Hence \(\E\,o_t^\lambda\le M_0(\lambda)\,m(\lambda)^t\) with \(M_0(\lambda):=\E\,o_0^\lambda\), which is \(1\) in the unobserved and \(\eu^{2\lambda\eps(\lambda\eps-\eps_*)}\) in the observed convention, and
\[
\MSEM_t,\ \MSE_t,\ \delta Z^2_t\ \le\ 4M_0(\lambda)\,m(\lambda)^t.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:reduction}(iii)--(iv), \(o_{t+1}\) is obtained from~\eqref{eq:recursion} with \(o_{L},o_{R}\) two independent copies of \(o_t\) and \(\Gamma\sim\nu\) independent of them. If \(C=1\), the inequality \((x+y)^\lambda\le x^\lambda+y^\lambda\) for \(\lambda\in(0,1]\) gives \(o_{t+1}^\lambda\le\eu^{\lambda\xi}(w^\lambda o_L^\lambda+(1-w)^\lambda o_R^\lambda)\), whose conditional expectation given \(C=1\) is at most \(\E\,\eu^{\lambda\xi}\cdot\frac{2}{1+\lambda}\,\E\,o_t^\lambda\) by Lemma~\ref{lem:labels}. If \(C=2\), dropping \((1-w_c)o_s\ge0\) gives \(o_{t+1}\le\eu^{\xi}o_c/w_c\); since \((w,D)\) is independent of \((o_L,o_R)\), Lemma~\ref{lem:labels} gives
\[
\E\bigl[w_c^{-\lambda}o_c^\lambda\bigm|C=2\bigr]=\int_0^1v^{1-\lambda}dv\;\E\,o_L^\lambda+\int_0^1v^{1-\lambda}dv\;\E\,o_R^\lambda=\frac{2}{2-\lambda}\,\E\,o_t^\lambda .
\]
Averaging the two cases gives the factor \(\E\,\eu^{\lambda\xi}\,[1/(1+\lambda)+1/(2-\lambda)]=m(\lambda)\). For the order parameters, \(p=o/(1+o)\le\min(o,1)\), so \(p^2\le p\le\min(o,1)\le\min(o,1)^\lambda\le o^\lambda\) and \(p(1-p)\le p\); now use~\eqref{eq:order}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
By Theorem~\ref{thm:curve}(i), \(\lambda_c\in(0,1)\) and \(h(\lambda_c;\eps)=\psi(\eps)\), so \(\ln m(\lambda_c)=-2\lambda_c\eps(\eps_*-\psi(\eps))\). Apply Proposition~\ref{prop:moments} with \(\lambda=\lambda_c\).
\end{proof}

\begin{remark}
No linearisation is needed: the first case of~\eqref{eq:recursion} is linear, and \(o_v\le\eu^{\xi_v}o_{c(v)}/w_c(v)\) holds exactly in the second. These two relations are the odds form of the linearised updates~\cite[Eqs.~(96), (98)]{kvkl}, which here are an identity and an upper bound.
\end{remark}

\section{The impossible side}\label{sec:impossible}

Throughout this section \(\eps>0\) and \(\eps_*<\psi(\eps)\) are fixed. We write \(\oh:=\min(o,1)\).

\begin{lemma}[Truncated path inequality]\label{lem:path}
Let \(v\) be an internal node and \(\delta\in(0,1)\).
\begin{enumerate}
\item[(i)] If \(C_v=1\), then \(\oh_v\ge\min(1,\eu^{\xi_v}w_v\,\oh_{L(v)})\) and \(\oh_v\ge\min(1,\eu^{\xi_v}(1-w_v)\,\oh_{R(v)})\).
\item[(ii)] If \(C_v=2\) and \(o_{s(v)}\le\delta\), then \(\oh_v\ge\min\bigl(1,\eu^{\xi_v}\oh_{c(v)}/(w_c(v)+\delta)\bigr)\).
\item[(iii)] If \(x_0,\dots,x_k\in[0,1]\), \(A_1,\dots,A_k>0\) and \(x_{i-1}\ge\min(1,A_ix_i)\) for \(1\le i\le k\), then \(x_0\ge\min(1,A_1,A_1A_2,\dots,A_1\cdots A_{k-1},A_1\cdots A_kx_k)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \(o_v\ge\eu^{\xi_v}w_vo_{L(v)}\ge\eu^{\xi_v}w_v\oh_{L(v)}\), and similarly for \(R(v)\). (ii) Write \(c=c(v)\). The denominator in~\eqref{eq:recursion} is at most \(w_c(v)/o_c+\delta\). If \(o_c\le1\), this is at most \((w_c(v)+\delta)/o_c\), so \(o_v\ge\eu^{\xi_v}o_c/(w_c(v)+\delta)\); if \(o_c>1\), it is at most \(w_c(v)+\delta\), so \(o_v\ge\eu^{\xi_v}/(w_c(v)+\delta)=\eu^{\xi_v}\oh_c/(w_c(v)+\delta)\). (iii) Induction on \(k\), using that \(y\mapsto\min(1,Ay)\) is nondecreasing and \(A\min(1,z)=\min(A,Az)\).
\end{proof}

In the second case of~\eqref{eq:recursion} the update decreases in the sibling's odds \(o_{s(v)}\): a sibling that is confidently wrong pushes the parent towards the correct value. A lower bound along a path therefore needs control of the siblings in the second case. In the first case no sibling control is needed, and in the second case the sibling is never on the path.

\subsection{The thinned path tree}

Fix \(\delta,\eta\in(0,1)\) and integers \(0\le t_0<T\), and suppose that
\begin{equation}\label{eq:hyp}
\pi_n:=\PP(o_n\le\delta)\ge1-\eta\qquad\text{for every }n\text{ with }t_0\le n\le T-1 .
\end{equation}
In \(\cT_T\), attach to every internal node \(v\) with \(\hgt(v)>t_0\) a coin \(\zeta_v\in\{0,1\}\) with \(\PP(\zeta_v=1)=(1-\eta)/\pi_{\hgt(v)-1}\in(0,1]\), which is well defined by~\eqref{eq:hyp} because \(t_0\le\hgt(v)-1\le T-1\); the coins being independent of each other and of the tree, and put \(\kappa_v:=\one[o_{s(v)}\le\delta]\,\zeta_v\) when \(C_v=2\). The \emph{thinned path tree} \(G\) is the random set of nodes defined from the root down: the root is in \(G\); a node \(v\in G\) with \(\hgt(v)>t_0\) has as \(G\)-children both of its children if \(C_v=1\), the carrier \(c(v)\) if \(C_v=2\) and \(\kappa_v=1\), and no child otherwise; nodes of height \(t_0\) have no \(G\)-children. Generation \(n\) of \(G\) consists of its nodes at depth \(n\), and there are \(s:=T-t_0\) generations after the root. Each \(G\)-edge from \(v\) to a child carries the weight
\[
\begin{aligned}
A\bigl(v,L(v)\bigr)&:=\eu^{\xi_v}w_v,\qquad A\bigl(v,R(v)\bigr):=\eu^{\xi_v}(1-w_v)&&\text{if }C_v=1,\\
A\bigl(v,c(v)\bigr)&:=\eu^{\xi_v}/\bigl(w_c(v)+\delta\bigr)&&\text{if }C_v=2\text{ and }\kappa_v=1,
\end{aligned}
\]
and for \(u\in G\) we let \(X(u)\) be the sum of \(\ln A\) over the edges of the path from the root to \(u\), so that \(X(\mathrm{root})=0\).

Let \(\Br=\Br_{\delta,\eta}\) be the branching random walk on \(\R\) started from one particle at \(0\) in which every particle, independently of the others, has offspring displaced from it by the points of the following point process: with probability \(1/2\), the two points \(\xi+\ln w\) and \(\xi+\ln(1-w)\); with probability \((1-\eta)/2\), the single point \(\xi-\ln(W+\delta)\); with probability \(\eta/2\), no point. Here \(\xi\sim N(-2\eps\eps_*,4\eps^2)\), \(w\) is uniform on \([0,1]\) and \(W\) has density \(2v\) on \([0,1]\), all independent. Its intensity transform is, for \(\theta\ge0\),
\begin{equation}\label{eq:mtilde}
\tilde m(\theta)=\tilde m_{\delta,\eta}(\theta):=\E\sum_i\eu^{\theta X_i}=\eu^{2\theta\eps(\theta\eps-\eps_*)}\Bigl[\frac1{1+\theta}+\frac{1-\eta}{2}\int_0^12v\,(v+\delta)^{-\theta}\,dv\Bigr].
\end{equation}

\begin{lemma}\label{lem:brw}
Assume~\eqref{eq:hyp}.
\begin{enumerate}
\item[(a)] For \(0\le n\le s\), the generations \(0,\dots,n\) of \(G\), with children ordered from left to right and with the positions \(X\), have the law of the generations \(0,\dots,n\) of \(\Br\).
\item[(b)] Conditionally on the generations \(0,\dots,s\) of \(G\) and their positions, the odds \(o_u\) of the nodes \(u\) of generation \(s\) are independent, each with the law of \(o_{t_0}\).
\end{enumerate}
\end{lemma}

\begin{proof}
By the labels of a subtree we mean the labels \(\Gamma\) of its internal nodes and, in the observed convention, the labels of its leaves. We prove~(a) by induction on \(n\); the case \(n=0\) is trivial. Let \(n<s\) and let \(\tau\) be a set of nodes of \(\cT_T\) at depths at most \(n\) that contains the root and the parent of each of its non-root nodes. Let \(\partial\tau\) be its nodes at depth \(n\), \(\tau^\circ:=\tau\setminus\partial\tau\), and \(E_\tau\) the event that the generations \(0,\dots,n\) of \(G\) form \(\tau\).

On \(E_\tau\), a node \(u\in\tau^\circ\) with two children in \(\tau\) has \(C_u=1\); a node with one child \(u'\) in \(\tau\) has \(C_u=2\), \(c(u)=u'\) and \(\kappa_u=1\); a node with no child in \(\tau\) has \(C_u=2\) and \(\kappa_u=0\). Hence \(E_\tau\) and the positions \(X(u)\), \(u\in\tau\), are measurable with respect to the \(\sigma\)-algebra \(\cA_\tau\) generated by: the labels \(\Gamma_u\) and coins \(\zeta_u\), \(u\in\tau^\circ\); and the labels of the subtree of \(x\), for every child \(x\notin\tau\) of a node of \(\tau^\circ\). (The event \(\kappa_u=1\) or \(\kappa_u=0\) involves \(o_{s(u)}\), a function of the labels of the subtree of a child of \(u\); when \(u\) has one child in \(\tau\), \(s(u)\) is the other child.)

Now let \(v\in\partial\tau\). Its \(G\)-children and their displacements are a function of \(\Gamma_v\), \(\zeta_v\) and the labels of the subtrees of the two children of \(v\) (through \(o_{s(v)}\), Lemma~\ref{lem:reduction}(iv)), that is, of \(\zeta_v\) and the labels of the subtree of \(v\). These are disjoint from the generators of \(\cA_\tau\). Indeed, a node \(u\in\tau^\circ\) has depth less than \(n\), so it is not in the subtree of \(v\). And if \(x\notin\tau\) is a child of a node of \(\tau^\circ\), then \(x\) has depth at most \(n\); \(x\) is not an ancestor of \(v\) or \(v\) itself, since \(\tau\) contains all ancestors of \(v\); and \(v\) is not a strict ancestor of \(x\), by depth; so the subtrees of \(x\) and \(v\) are disjoint. Distinct nodes of \(\partial\tau\) have the same depth, hence disjoint subtrees. By Lemma~\ref{lem:reduction}(iv) and the independence of the coins, the offspring of the nodes \(v\in\partial\tau\) are therefore independent of each other and of \(\cA_\tau\).

The offspring of each \(v\in\partial\tau\) has the offspring law of \(\Br\). Indeed \(\Gamma_v\sim\nu\), which gives the probabilities of the two cases and, by Lemma~\ref{lem:labels}, the laws of \(\xi_v\sim N(-2\eps\eps_*,4\eps^2)\), \(w_v\) and \(w_c(v)\), all independent. If \(C_v=2\), then \(o_{L(v)}\) and \(o_{R(v)}\) are functions of the labels of the subtrees of the children, so they are independent of \(\Gamma_v\), each with the law of \(o_{\hgt(v)-1}\); since \(v\) has depth \(n<s\), its height satisfies \(t_0<\hgt(v)\le T\), so~\eqref{eq:hyp} applies at \(\hgt(v)-1\), and \(\PP(\kappa_v=1\mid\Gamma_v)=\pi_{\hgt(v)-1}\cdot(1-\eta)/\pi_{\hgt(v)-1}=1-\eta\), and \(\kappa_v\) is independent of \(\Gamma_v\). Thus, conditionally on \(E_\tau\) and on the positions of the nodes of \(\tau\), the nodes of \(\partial\tau\) reproduce independently according to the offspring law of \(\Br\). Summing over \(\tau\) proves~(a) for \(n+1\).

For~(b), take \(n=s\) in the construction above. For \(u\in\partial\tau\), \(o_u\) is a function of the labels of the subtree of \(u\) (Lemma~\ref{lem:reduction}(iv)), so by the same disjointness the \(o_u\), \(u\in\partial\tau\), are independent of each other and of \(\cA_\tau\), each with the law of \(o_{t_0}\).
\end{proof}

\begin{lemma}[Perturbation]\label{lem:perturb}
There are \(\delta,\eta\in(0,1)\) with \(\inf_{\theta\ge0}\tilde m_{\delta,\eta}(\theta)>1\).
\end{lemma}

\begin{proof}
Choose \(\Theta\ge2\) with \(\eu^{2\theta\eps(\theta\eps-\eps_*)}/(1+\theta)\ge2\) for all \(\theta\ge\Theta\); then \(\tilde m_{\delta,\eta}\ge2\) on \([\Theta,\infty)\) for all \(\delta,\eta\). Let \(\delta_n=\eta_n=1/(n+1)\) and \(F_n:=\ln\tilde m_{\delta_n,\eta_n}\) on \([0,\Theta]\). Each \(F_n\) is continuous, by dominated convergence (the integrand is at most \(2\delta_n^{-\Theta}\)); \(F_n\) is nondecreasing in \(n\); and by monotone convergence and Lemma~\ref{lem:labels}, \(F_n\uparrow\ln m\) on \([0,2)\) and \(F_n\uparrow+\infty\) on \([2,\Theta]\). The limit is positive on \([0,\Theta]\) by Corollary~\ref{cor:frozen}(b). The open sets \(\{F_n>0\}\) increase and cover the compact set \([0,\Theta]\), so \(F_n>0\) on \([0,\Theta]\) for some \(n\), and then \(\min_{[0,\Theta]}F_n>0\) by continuity.
\end{proof}

For instance, for \(\eps=3\) and \(\eps_*=0.8<\psi(3)=0.83175\ldots\), the choice \(\delta=10^{-3}\), \(\eta=10^{-2}\) gives \(\min\tilde m\approx1.024\) on a grid of step \(0.01\) in \([0,6]\) (Section~\ref{sec:numerics}).

\begin{lemma}[Survival above a barrier]\label{lem:barrier}
Let \(\delta,\eta\) be as in Lemma~\ref{lem:perturb}. There are \(k\in\N\), \(b\ge0\) and \(\rho>0\) such that, for every \(j\ge1\), with probability at least \(\rho\) the branching random walk \(\Br\) has a particle \(u\) in generation \(jk\) with \(X(u)>0\) and \(X(u_i)\ge-b\) for all its ancestors \(u_i\), \(i\le jk\).
\end{lemma}

\begin{proof}
Let \(\mu\) be the intensity measure of the offspring point process, \(\mu(B):=\E\,\#\{i:X_i\in B\}\), with total mass \(\tilde m(0)=(3-\eta)/2\in(1,3/2)\); let \(\hat\mu:=\mu/\tilde m(0)\) and \(\Lambda(\theta):=\ln\int\eu^{\theta x}\hat\mu(dx)\). By~\eqref{eq:mtilde} and Lemma~\ref{lem:labels} (\(\E w^\theta<\infty\) for \(\theta>-1\), and \(\ln(W+\delta)\) is bounded), \(\Lambda\) is finite and real-analytic on \((-1,\infty)\), and \(\Lambda(\theta)\to\infty\) as \(\theta\to\infty\). Since every point of the offspring process contains the same Gaussian summand \(\xi\), independent of the rest, \(\hat\mu\) is a Gaussian law convolved with a probability measure, so it is not a point mass.

\emph{Step 1 (many-to-one).} For measurable \(f\ge0\), \(\E\sum_{|u|=n}f(X(u))=\tilde m(0)^n\,\E f(\hat S_n)\), where \(\hat S_n\) is a random walk with step law \(\hat\mu\); this follows by induction on \(n\), conditioning on the first generation and using the branching property.

\emph{Step 2.} \(N_n:=\#\{|u|=n:X(u)>0\}\) satisfies \(\E N_n\to\infty\). Let \(\theta^*\) minimise \(\Lambda\) on \([0,\infty)\); by Lemma~\ref{lem:perturb}, \(\tilde m(\theta^*)=\tilde m(0)\eu^{\Lambda(\theta^*)}>1\). If \(\theta^*>0\), then \(\Lambda'(\theta^*)=0\), and the tilted law \(\hat\nu(dx):=\eu^{\theta^*x-\Lambda(\theta^*)}\hat\mu(dx)\) has mean \(0\) and variance \(\Lambda''(\theta^*)\in(0,\infty)\). With \(\tilde S_n\) a random walk with step law \(\hat\nu\),
\[
\E N_n=\tilde m(0)^n\,\PP(\hat S_n>0)=\tilde m(0)^n\eu^{n\Lambda(\theta^*)}\,\E\bigl[\eu^{-\theta^*\tilde S_n}\one[\tilde S_n>0]\bigr]\ge\tilde m(\theta^*)^n\,\eu^{-\theta^*\sqrt n}\,\PP\bigl(0<\tilde S_n\le\sqrt n\bigr),
\]
and the last probability converges to a positive limit by the central limit theorem~\cite{durrett}. If \(\theta^*=0\), then \(\Lambda'(0)\ge0\), that is, \(\hat\mu\) has nonnegative mean; then \(\PP(\hat S_n>0)\) tends to \(1\) by the law of large numbers if the mean is positive, and to \(1/2\) by the central limit theorem if it is zero~\cite{durrett}, so \(\E N_n\ge\tilde m(0)^n/4\) for large \(n\). In both cases \(\E N_n\to\infty\).

\emph{Step 3.} Fix \(k\) with \(\E N_k>1\). As \(b\uparrow\infty\), \(\#\{|u|=k:X(u)>0,\ \min_{i\le k}X(u_i)\ge-b\}\uparrow N_k\), because generation \(k\) has at most \(2^k\) particles; by monotone convergence some \(b\ge0\) gives \(\E\,\#\{\ldots\}>1\).

\emph{Step 4 (embedded Galton--Watson process).} For a particle \(v\), let \(\mathcal D(v)\) be the set of its descendants \(u\) in generation \(|v|+k\) with \(X(u)-X(v)>0\) and \(X(u')-X(v)\ge-b\) for every \(u'\) on the path from \(v\) to \(u\). Let \(\mathcal Z_0:=\{\mathrm{root}\}\) and \(\mathcal Z_{j+1}:=\bigcup_{v\in\mathcal Z_j}\mathcal D(v)\). By the branching property, \((|\mathcal Z_j|)_{j\ge0}\) is a Galton--Watson process whose offspring law is that of \(|\mathcal D(\mathrm{root})|\in\{0,\dots,2^k\}\), with mean larger than \(1\) by Step~3; in particular the offspring law is not the point mass at \(1\). By~\cite[Prop.~5.4, p.~135]{lp}, for a Galton--Watson process with offspring generating function \(f\) and extinction probability \(q\), ``Provided \(p_1\neq1\), we have (i) \(q=1\Leftrightarrow f'(1)\le1\)'', where \(f'(1)\) is the mean number of offspring~\cite[Eq.~(5.3)]{lp}. Hence \(\rho:=1-q>0\), and \(\PP(\mathcal Z_j\ne\emptyset)\ge\rho\) for all \(j\). On \(\{\mathcal Z_j\ne\emptyset\}\), let \(u\in\mathcal Z_j\); its ancestors \(u_{ik}\) lie in \(\mathcal Z_i\), so \(X(u_{ik})>X(u_{(i-1)k})\) for \(1\le i\le j\). Hence \(X(u_{ik})>0\) for \(i\ge1\), in particular \(X(u)>0\), and every \(u'\) on the path strictly between \(u_{(i-1)k}\) and \(u_{ik}\) has \(X(u')\ge X(u_{(i-1)k})-b\ge-b\).
\end{proof}

\subsection{A bound uniform in the depth}

\begin{lemma}[One step of the first case]\label{lem:step}
Let \(K\ge0\) satisfy \(\PP(\eu^{\xi}w\ge\eu^{-K})\ge1/2\), where \(\xi\sim N(-2\eps\eps_*,4\eps^2)\) and \(w\) is uniform on \([0,1]\) and independent of \(\xi\). Then for all integers \(n,r\ge0\) and every \(x>0\),
\[
\PP\bigl(o_{n+r}\ge\eu^{-rK}x\bigr)\ge4^{-r}\,\PP(o_n\ge x).
\]
\end{lemma}

\begin{proof}
Such a \(K\) exists because \(\eu^{\xi}w>0\) almost surely. By induction on \(r\) it suffices to take \(r=1\). Let \(v\) be the root of \(\cT_{n+1}\). If \(C_v=1\), then~\eqref{eq:recursion} gives \(o_v\ge\eu^{\xi_v}w_v\,o_{L(v)}\), since \((1-w_v)\,o_{R(v)}>0\). By Lemma~\ref{lem:reduction}(iv), \(C_v\), \(w_v\) and \(\xi_v=2\eps(\eta'_v-\eps_*)\) are independent, with \(C_v\) uniform on \(\{1,2\}\) and \((\xi_v,w_v)\) distributed as \((\xi,w)\); and \(\Gamma_v\) is independent of \(o_{L(v)}\), which has the law of \(o_n\). Hence
\[
\begin{aligned}
\PP(o_{n+1}\ge\eu^{-K}x)&\ge\PP\bigl(C_v=1,\ \eu^{\xi_v}w_v\ge\eu^{-K},\ o_{L(v)}\ge x\bigr)\\
&=\tfrac12\,\PP(\eu^{\xi}w\ge\eu^{-K})\,\PP(o_n\ge x)\ge\tfrac14\,\PP(o_n\ge x).
\end{aligned}\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Choose, in this order:
\begin{enumerate}
\item \(\delta,\eta\in(0,1)\) by Lemma~\ref{lem:perturb}, then \(k,b,\rho\) by Lemma~\ref{lem:barrier}, and \(K\) as in Lemma~\ref{lem:step};
\item \(L_0\ge0\) with \(\PP(o_0\ge\eu^{-L_0})\ge1/2\), which exists since \(o_0>0\) almost surely;
\item \(L:=\max(L_0,K+\ln(1/\delta))\), \(L':=L+kK\), \(c_1:=\eu^{-(b+L')}\) and \(\rho_1:=\rho\,\eta\,4^{-k-1}\).
\end{enumerate}
These depend only on \(\eps\), \(\eps_*\) and the leaf convention, and \(c_1\le\eu^{-L'}\le\eu^{-L}\le\delta<1\) and \(\rho_1<\eta\).

\emph{Bad heights.} Call a height \(n\ge0\) \emph{bad} if \(\PP(o_n>\delta)>\eta\), and \emph{good} otherwise; so \(n\) is good if and only if \(\pi_n=\PP(o_n\le\delta)\ge1-\eta\). By Lemma~\ref{lem:reduction}(iv), the odds \(o_v\) of a node \(v\) of height \(n\), in a tree of any depth, have the law of \(o_n\). So whether \(n\) is bad is decided by the law of \(o_n\) alone, and the heights \(t_1\) and \(t_0\) chosen below are deterministic functions of \(t\), not of the sample.

\emph{The first bound.} Fix \(t\ge0\); we show \(\PP(o_t\ge c_1)\ge\rho_1\). If \(t\) is bad, then \(\PP(o_t\ge c_1)\ge\PP(o_t>\delta)>\eta>\rho_1\). Let \(t\) be good. If some height \(n<t\) is bad, let \(n_1\) be the largest one and \(t_1:=n_1+1\); otherwise let \(t_1:=0\). Every height in \([t_1,t]\) is good. Moreover \(\PP(o_{t_1}\ge\eu^{-L})\ge\eta/4\). Indeed, if \(t_1=0\), then \(\PP(o_0\ge\eu^{-L})\ge\PP(o_0\ge\eu^{-L_0})\ge1/2\); if \(t_1=n_1+1\), Lemma~\ref{lem:step} with \(r=1\) and \(x=\delta\) gives \(\PP(o_{t_1}\ge\delta\eu^{-K})\ge\frac14\PP(o_{n_1}\ge\delta)\ge\frac14\PP(o_{n_1}>\delta)>\eta/4\), and \(\delta\eu^{-K}\ge\eu^{-L}\). Write \(t-t_1=jk+r\) with integers \(j\ge0\) and \(0\le r<k\), and put \(t_0:=t_1+r\). By Lemma~\ref{lem:step},
\begin{equation}\label{eq:bottom}
\PP\bigl(o_{t_0}\ge\eu^{-L'}\bigr)\ge\PP\bigl(o_{t_0}\ge\eu^{-rK-L}\bigr)\ge4^{-r}\,\PP\bigl(o_{t_1}\ge\eu^{-L}\bigr)\ge4^{-k}\eta/4 .
\end{equation}
If \(j=0\), then \(t_0=t\) and \(\PP(o_t\ge c_1)\ge\PP(o_t\ge\eu^{-L'})\ge4^{-k}\eta/4\ge\rho_1\).

Let \(j\ge1\) and \(T:=t\), so that \(0\le t_0<T\) and \(s=T-t_0=jk\). The heights \(t_0,\dots,T-1\) lie in \([t_1,t]\), so they are good and~\eqref{eq:hyp} holds. Build \(G\) in \(\cT_t\). By Lemmas~\ref{lem:brw}(a) and~\ref{lem:barrier}, with probability at least \(\rho\) there is a node \(u\) in generation \(jk\) of \(G\) with \(X(u)>0\) whose path from the root stays at or above \(-b\); let \(u^*\) be the first such node in a fixed order of the nodes, a function of the generations of \(G\) and their positions. By Lemma~\ref{lem:brw}(b) and~\eqref{eq:bottom}, \(\PP(u^*\text{ exists and }o_{u^*}\ge\eu^{-L'})\ge\rho\,4^{-k}\eta/4=\rho_1\). On this event, let \(\mathrm{root}=u^*_0,u^*_1,\dots,u^*_{jk}=u^*\) be the path to \(u^*\). Each of its edges is a \(G\)-edge, so it falls under Lemma~\ref{lem:path}(i), or under Lemma~\ref{lem:path}(ii), whose hypothesis \(o_{s(v)}\le\delta\) holds because \(\kappa_v=1\). Lemma~\ref{lem:path}(iii), with \(A_1\cdots A_i=\eu^{X(u^*_i)}\), gives
\[
\oh_{\mathrm{root}}\ge\min\bigl(1,\eu^{X(u^*_1)},\dots,\eu^{X(u^*_{jk-1})},\eu^{X(u^*)}\oh_{u^*}\bigr)\ge\min(1,\eu^{-b},\eu^{-L'})\ge c_1 ,
\]
because \(X(u^*)>0\) and \(\oh_{u^*}\ge\eu^{-L'}\). As \(c_1<1\), this means \(o_t\ge c_1\). Hence \(\PP(o_t\ge c_1)\ge\rho_1\) for every \(t\ge0\).

\emph{The second bound.} Let \(t\ge1\), let \(\mathrm{root}\) be the root of \(\cT_t\), and let \(K_2\ge0\) satisfy \(\PP(\eu^{\xi}/(1-W)\le\eu^{K_2})\ge1/2\), where \(\xi\) is as in Lemma~\ref{lem:step} and \(W\) has density \(2v\) on \([0,1]\) and is independent of \(\xi\). If \(C_{\mathrm{root}}=2\), dropping the term \(w_c(\mathrm{root})/o_{c(\mathrm{root})}>0\) in~\eqref{eq:recursion} gives \(o_{\mathrm{root}}\le\eu^{\xi_{\mathrm{root}}}/((1-w_c(\mathrm{root}))\,o_{s(\mathrm{root})})\). By Lemmas~\ref{lem:reduction}(iv) and~\ref{lem:labels}, \(C_{\mathrm{root}}=2\) with probability \(1/2\), and given \(C_{\mathrm{root}}=2\), \(w_c(\mathrm{root})\) has the law of \(W\) and is independent of \(\xi_{\mathrm{root}}\). The odds \(o_{L(\mathrm{root})}\) and \(o_{R(\mathrm{root})}\) are independent of \(\Gamma_{\mathrm{root}}\), each with the law of \(o_{t-1}\), and \(s(\mathrm{root})\) is determined by \(\Gamma_{\mathrm{root}}\); so, given \(\Gamma_{\mathrm{root}}\), \(o_{s(\mathrm{root})}\) has the law of \(o_{t-1}\). By the first bound at \(t-1\),
\[
\PP\bigl(o_t\le\eu^{K_2}/c_1\bigr)\ge\PP\Bigl(C_{\mathrm{root}}=2,\ \frac{\eu^{\xi_{\mathrm{root}}}}{1-w_c(\mathrm{root})}\le\eu^{K_2},\ o_{s(\mathrm{root})}\ge c_1\Bigr)\ge\frac12\cdot\frac12\cdot\rho_1 .
\]

\emph{Conclusion.} Put \(c:=c_1\eu^{-K_2}\in(0,1)\) and \(\rho':=\rho_1/4\). Then \(\PP(o_t\ge c)\ge\PP(o_t\ge c_1)\ge\rho'\) for \(t\ge0\), and \(\PP(o_t\le1/c)\ge\rho'\) for \(t\ge1\). Since \(p=o/(1+o)\) is increasing in \(o\), \eqref{eq:order} gives \(\MSEM_t=4\E[p_t^2]\ge4\rho'(c/(1+c))^2\), and \(\MSE_t=4\E[p_t]\ge\MSEM_t\) because \(p_t\le1\).
\end{proof}

\begin{remark}[Where the location of the minimiser enters]\label{rem:minimiser}
Lemma~\ref{lem:perturb} needs \(m(\theta)>1\) for every \(\theta>0\), not only on \((0,1]\), because the branching random walk sees all exponents \(\theta\ge0\). This holds because the minimiser of \(h(\cdot\,;\eps)\) over \((0,2)\) lies in \((0,\lambda_0)\subset(0,1)\) for every \(\eps\) (Theorem~\ref{thm:curve}(i)), while \(m=+\infty\) on \([2,\infty)\). In the language of travelling waves: the minimiser in~\eqref{eq:psi} never reaches the endpoint \(\lambda=1\).
\end{remark}

\subsection{The Bayes line}\label{sec:bayes}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
\emph{Monotonicity of \(\mathrm{MMSE}_t\).} Fix \(t\ge0\) and consider \(\cT_{t+1}\). Let \(V\) be the set of its \(2^t\) nodes of height \(1\), and let \(\mathcal G\subset\mathcal R_{t+1}\) be the \(\sigma\)-algebra generated by the gates and outcomes of the internal nodes of height at least \(2\) and, in the observed convention, by the outcomes \(y_v\), \(v\in V\). Since \(\E[Z_*\mid\mathcal G]\) is \(\mathcal R_{t+1}\)-measurable, \(\mathrm{MMSE}_{t+1}\le\E[(Z_*-\E[Z_*\mid\mathcal G])^2]\). The right-hand side depends only on the joint law of \(Z_*\) and the generators of \(\mathcal G\). We show that, when \(V\) is identified with the leaves of \(\cT_t\), this is the joint law of \(Z_*\) and the record of \(\cT_t\); then the right-hand side equals \(\mathrm{MMSE}_t\).
\begin{enumerate}
\item[(1)] The bits \(x^*_v\), \(v\in V\), are independent and uniform on \(\{0,1\}\). Indeed, \(x^*_v\) is the root bit of the subtree of depth \(1\) below \(v\), which is uniform by Lemma~\ref{lem:reduction}(iv), and these \(2^t\) subtrees are driven by disjoint, independent randomness: their leaf bits, gates, draws of the outcomes \(b'\) and Gaussian noises \(\eta\).
\item[(2)] By Lemma~\ref{lem:reduction}(i), after the gates of height \(1\) the teacher's kept qubits are in the basis states \(|x^*_v\rangle\), \(v\in V\). From there on the teacher's process consists of the gates of height at least \(2\), which are fresh independent Haar draws; the outcomes \(b'_v\), whose conditional law given everything before depends only on the two input bits and \(w_v\); the outcomes \(y_v=\eps_*s^*_v+\eta_v\) with fresh noises \(\eta_v\); and the final measurement \(Z_*=s^*_{\mathrm{root}}\). So, conditionally on everything up to height \(1\), this process depends on the past only through the bits \(x^*_v\), \(v\in V\), and it has the law of the teacher's process on \(\cT_t\) started from the leaf bits \(x^*_v\).
\item[(3)] In the observed convention, \(y_v=\eps_*s^*_v+\eta_v\) for \(v\in V\), where the \(\eta_v\) are standard Gaussians, independent of each other, of the leaf bits, of the gates, of the draws of the outcomes \(b'\) and of the other noises (Lemma~\ref{lem:reduction}(i)). So, given the bits \(x^*_v\), \(v\in V\), the outcomes \(y_v\), \(v\in V\), are independent of the process in~(2) and have the law of the leaf outcomes of \(\cT_t\) given its leaf bits.
\end{enumerate}
By~(1)--(3), the joint law of the bits \(x^*_v\), \(v\in V\), the generators of \(\mathcal G\) and \(Z_*\) equals the joint law of the leaf bits, the record and \(Z_*\) in \(\cT_t\). Hence \(\mathrm{MMSE}_{t+1}\le\mathrm{MMSE}_t\). This holds for every \(\eps_*\ge0\) and either leaf convention.

\emph{The Bayes line.} Let \(\eps=\eps_*\). By Lemma~\ref{lem:reduction}(ii), the student then runs the forward recursion of the classical model of Lemma~\ref{lem:reduction}(i) with the true strength. By induction over the heights, using that the two subtrees of a node are driven by independent randomness, \(q_v(x)\) is proportional, with a factor that does not depend on \(x\), to the conditional density, given the gates, of the outcomes in the subtree of \(v\) jointly with the event \(x^*_v=x\). At the root this says that the student's posterior of the root qubit is the conditional law of \(Z_*\) given \(\mathcal R_t\). Let \(\pi:=\PP(Z_*=1\mid\mathcal R_t)\). Then \(p_t=1-\pi\) if \(Z_*=1\) and \(p_t=\pi\) if \(Z_*=-1\), so
\[
\E[p_t^2\mid\mathcal R_t]=\E[p_t(1-p_t)\mid\mathcal R_t]=\pi(1-\pi),\qquad\E[p_t\mid\mathcal R_t]=2\pi(1-\pi),\qquad\operatorname{Var}(Z_*\mid\mathcal R_t)=4\pi(1-\pi),
\]
and~\eqref{eq:order} gives \(\MSEM_t=\delta Z^2_t=\MSE_t/2=\mathrm{MMSE}_t\), in agreement with~\cite[Eq.~(12)]{kvkl}.

\emph{The limit.} By the two steps above, at \(\eps=\eps_*\) these quantities are nonincreasing in \(t\), so they converge. If \(\eps_*<\psi(\eps_*)\), part~(b) at \(\eps=\eps_*\) bounds \(\MSEM_t\) below by \(4\rho'(c/(1+c))^2\) for every \(t\), so the limit is positive. By Theorem~\ref{thm:curve}(iii), \(\eps_*<\psi(\eps_*)\) if and only if \(\eps_*<\eps_B=\sqrt{2\ln(4/3)}\).
\end{proof}

Since \(\MSEM_t\ge\mathrm{MMSE}_t\) for every student (Section~\ref{sec:model}), for \(\eps_*<\eps_B\) the positive limit of \(\mathrm{MMSE}_t\) bounds \(\MSEM_t\) below uniformly in \(t\) and in \(\eps\), in line with the theorem of~\cite[Sec.~X, p.~22]{kvkl} recalled after Theorem~\ref{thm:curve}; for such \(\eps_*\), part~(b) applies to every \(\eps\) as well, since \(\psi\ge\eps_B\). For \(\eps_*>\eps_B\) the limit of \(\mathrm{MMSE}_t\) is zero, by part~(a) at \(\eps=\eps_*\).

\section{The boundary}\label{sec:curve}

\begin{proof}[Proof of Theorem~\ref{thm:curve}(i)]
Since \(2+\theta-\theta^2=(1+\theta)(2-\theta)\), we have \(g(\theta)=\ln3-\ln(1+\theta)-\ln(2-\theta)\), \(g'(\theta)=(2\theta-1)/((1+\theta)(2-\theta))\) and \(g''(\theta)=(1+\theta)^{-2}+(2-\theta)^{-2}>0\) on \((0,2)\); also \(g(0)=g(1)=\ln(3/2)\) and \(g'(1)=1/2\). Let \(k(\theta):=\theta g'(\theta)-g(\theta)\). Then \(k'(\theta)=\theta g''(\theta)>0\), \(k(0+)=-\ln(3/2)<0\) and \(k(1)=1/2-\ln(3/2)>0\), so \(k\) has a unique zero \(\lambda_0\in(0,1)\) and none elsewhere in \((0,2)\). Since \(\partial_\theta h(\theta;\eps)=\eps+k(\theta)/(2\eps\theta^2)\),
\[
2\eps\theta^2\,\partial_\theta h(\theta;\eps)=K_\eps(\theta):=2\eps^2\theta^2+k(\theta),
\]
which is strictly increasing on \((0,2)\) (\(K_\eps'=4\eps^2\theta+\theta g''>0\)), with \(K_\eps(0+)=-\ln(3/2)<0<2\eps^2\lambda_0^2=K_\eps(\lambda_0)\). So \(h(\cdot\,;\eps)\) has a unique critical point \(\lambda_c(\eps)\in(0,\lambda_0)\) in \((0,2)\), is strictly decreasing on \((0,\lambda_c]\) and strictly increasing on \([\lambda_c,2)\), and \(\psi(\eps)=h(\lambda_c(\eps);\eps)=\min_{(0,2)}h(\cdot\,;\eps)\). The function \(K_\eps(\theta)\) is real-analytic in \((\theta,\eps)\) with \(\partial_\theta K_\eps>0\), so \(\lambda_c\) is real-analytic by the implicit function theorem; it is strictly decreasing because \(K_\eps(\theta)\) increases strictly with \(\eps\). Next, \(2\eps^2\lambda_c^2=-k(\lambda_c)<-k(0+)=\ln(3/2)\). Finally, for \(\theta<\lambda_0\) we have \(k(\theta)<0\), so \(K_\eps(\theta)<0\) for small \(\eps\), which gives \(\lambda_c(\eps)>\theta\); hence \(\lambda_c(\eps)\to\lambda_0\) as \(\eps\to0\).
\end{proof}

\begin{corollary}\label{cor:frozen}
Let \(\eps>0\) and let \(m\) be as in~\eqref{eq:m}.
\begin{enumerate}
\item[(a)] If \(\eps_*>\psi(\eps)\), then \(m(\lambda_c(\eps))=\exp(-2\lambda_c\eps(\eps_*-\psi(\eps)))<1\).
\item[(b)] If \(\eps_*<\psi(\eps)\), then \(m(\theta)>1\) for every \(\theta\ge0\), and \(\inf_{\theta\in[0,2)}m(\theta)>1\).
\end{enumerate}
\end{corollary}

\begin{proof}
(a) \(\ln m(\lambda_c)=2\lambda_c\eps(h(\lambda_c;\eps)-\eps_*)\) and \(h(\lambda_c;\eps)=\psi(\eps)\). (b) For \(\theta\in(0,2)\), \(\ln m(\theta)=2\theta\eps(h(\theta;\eps)-\eps_*)\ge2\theta\eps(\psi(\eps)-\eps_*)>0\) by part~(i) of Theorem~\ref{thm:curve}; \(m(0)=3/2\); and \(m=+\infty\) on \([2,\infty)\). Since \(m\) is continuous on \([0,2)\) and tends to \(+\infty\) as \(\theta\uparrow2\), its infimum over \([0,2)\) is attained and exceeds \(1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve}(ii)--(v)]
\emph{(iii), global minimum.} By the arithmetic--geometric mean inequality, \(h(\lambda;\eps)\ge2\sqrt{g(\lambda)/2}=\sqrt{2g(\lambda)}\), with equality if and only if \(\eps=\sqrt{g(\lambda)/2}/\lambda\). Since \((1+\lambda)(2-\lambda)\le9/4\), with equality only at \(\lambda=1/2\), we have \(g(\lambda)\ge\ln(4/3)\), with equality only at \(\lambda=1/2\). Hence \(h(\lambda;\eps)\ge\eps_B\) for all \(\lambda\in(0,1]\), with equality only for \(\lambda=1/2\) and \(\eps=2\sqrt{\ln(4/3)/2}=\eps_B\). So \(\psi(\eps)\ge\eps_B\) with equality only at \(\eps=\eps_B\); and \(h(1/2;\eps_B)=\eps_B/2+\ln(4/3)/\eps_B=\eps_B\), so \(\psi(\eps_B)=\eps_B\) and \(\lambda_c(\eps_B)=1/2\).

\emph{(iii), the Bayes line.} For \(\lambda\in(0,1)\), \(h(\lambda;\eps)\le\eps\) if and only if \(g(\lambda)/(2\lambda(1-\lambda))\le\eps^2\), and \(h(1;\eps)>\eps\). With \(u:=\lambda(1-\lambda)\in(0,1/4]\), \(g(\lambda)/(2\lambda(1-\lambda))=\phi(u)/2\), where \(\phi(u):=\ln(3/(2+u))/u\) has \(\phi'(u)=-[u/(2+u)+\ln(3/(2+u))]/u^2<0\) on \((0,1)\). So the minimum of \(g(\lambda)/(2\lambda(1-\lambda))\) over \(\lambda\in(0,1)\) is \(\phi(1/4)/2=2\ln(4/3)=\eps_B^2\), attained only at \(\lambda=1/2\). Since the minimum in~\eqref{eq:psi} is attained, \(\psi(\eps)<\eps\) if and only if \(\eps>\eps_B\), and \(\psi(\eps)>\eps\) if and only if \(\eps<\eps_B\).

\emph{(ii).} By part~(i), \(\psi(\eps)=h(\lambda_c(\eps);\eps)\) is real-analytic, and since \(\partial_\lambda h(\lambda_c;\eps)=0\), \(\psi'(\eps)=\partial_\eps h(\lambda_c;\eps)=\lambda_c-g(\lambda_c)/(2\lambda_c\eps^2)\). If \(\psi'(\eps)=0\), then \(g(\lambda_c)=2\lambda_c^2\eps^2\), and then \(0=\partial_\lambda h(\lambda_c;\eps)=\eps+(\lambda_cg'(\lambda_c)-g(\lambda_c))/(2\lambda_c^2\eps)=g'(\lambda_c)/(2\lambda_c\eps)\), so \(\lambda_c=1/2\) and \(\eps^2=g(1/2)/(2\cdot1/4)=2\ln(4/3)\), that is, \(\eps=\eps_B\). Hence \(\psi'\) has constant sign on \((0,\eps_B)\) and on \((\eps_B,\infty)\). Since \(\psi(\eps)\ge\min_{0<\lambda\le1}g(\lambda)/(2\lambda\eps)\ge\ln(4/3)/(2\eps)\to\infty\) as \(\eps\to0\), \(\psi'<0\) on \((0,\eps_B)\); since \(\psi(\eps)>\psi(\eps_B)\) for \(\eps>\eps_B\), \(\psi'>0\) on \((\eps_B,\infty)\).

\emph{(iv).} Let \(\mu_0:=\sqrt{\ln(3/2)/2}=\eps_\infty/2\). Lower bound, for every \(\eps>0\): \(2+\lambda-\lambda^2\le2+\lambda\) and \(\ln(1+\lambda/2)\le\lambda/2\) give \(g(\lambda)\ge\ln(3/2)-\lambda/2\), so \(h(\lambda;\eps)\ge\lambda\eps+\ln(3/2)/(2\lambda\eps)-1/(4\eps)\ge\eps_\infty-1/(4\eps)\). Upper bound for \(\eps>\mu_0\): at \(\lambda=\mu_0/\eps\in(0,1)\), \(g(\lambda)<\ln(3/2)\) because \((1+\lambda)(2-\lambda)>2\) on \((0,1)\), so \(\psi(\eps)\le h(\mu_0/\eps;\eps)=\mu_0+g(\mu_0/\eps)/(2\mu_0)<\mu_0+\ln(3/2)/(2\mu_0)=\eps_\infty\). At \(\eps=\mu_0\): \(h(1;\mu_0)=\mu_0+\ln(3/2)/(2\mu_0)=\eps_\infty\), and \(\psi(\mu_0)=h(\lambda_c(\mu_0);\mu_0)<h(1;\mu_0)\) because \(\lambda_c(\mu_0)<\lambda_0<1\) and \(h(\cdot\,;\mu_0)\) is strictly increasing on \([\lambda_c(\mu_0),2)\). With~(ii), \(\psi(\eps)\uparrow\eps_\infty\) as \(\eps\to\infty\).

\emph{(v).} \(\eps\,\psi(\eps)=\min_{0<\lambda\le1}[\lambda\eps^2+g(\lambda)/(2\lambda)]\) lies between \(\min_{0<\lambda\le1}g(\lambda)/(2\lambda)\) and the value of the bracket at \(\lambda_0\), which is \(\lambda_0\eps^2+g(\lambda_0)/(2\lambda_0)\). Since \((g/\lambda)'=k/\lambda^2\) is negative on \((0,\lambda_0)\) and positive on \((\lambda_0,2)\), the minimum of \(g(\lambda)/(2\lambda)\) over \((0,1]\) is \(c_0=g(\lambda_0)/(2\lambda_0)\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reentrance}]
By Theorem~\ref{thm:curve}(ii)--(iv), \(\psi\) is continuous, decreases strictly from \(+\infty\) to \(\eps_B\) on \((0,\eps_B]\), and increases strictly from \(\eps_B\) towards the value \(\eps_\infty\), which it does not attain, on \([\eps_B,\infty)\). For \(\eps_*\in(\eps_B,\eps_\infty)\) the set \(\{\psi<\eps_*\}\) is therefore an open interval \((\eps_-,\eps_+)\) with \(\psi(\eps_\pm)=\eps_*\) and \(0<\eps_-<\eps_B<\eps_+<\infty\), and \(\psi>\eps_*\) outside \([\eps_-,\eps_+]\). It contains \(\eps_*\), since \(\psi(\eps_*)<\eps_*\) by Theorem~\ref{thm:curve}(iii). The claims for \(\eps_*\ge\eps_\infty\) and \(\eps_*<\eps_B\) follow in the same way, and Theorem~\ref{thm:main} completes the proof.
\end{proof}

\begin{table}[t]
\centering
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
\(\eps\) & \(\lambda_c(\eps)\) & \(\psi(\eps)\) & \(\eps\) & \(\lambda_c(\eps)\) & \(\psi(\eps)\)\\
\midrule
\(0.1\) & \(0.90072881\) & \(2.09804399\) & \(1\) & \(0.40398532\) & \(0.76512189\)\\
\(0.3\) & \(0.79175937\) & \(0.92428736\) & \(2\) & \(0.21803274\) & \(0.80717635\)\\
\(0.5\) & \(0.64914850\) & \(0.78304879\) & \(3\) & \(0.14782831\) & \(0.83175260\)\\
\(\eps_B\) & \(0.5\) & \(0.75852762\) & \(10\) & \(0.04495841\) & \(0.87689429\)\\
\(0.8\) & \(0.48089470\) & \(0.75881574\) & \(100\) & \(0.00450251\) & \(0.89803068\)\\
\bottomrule
\end{tabular}
\caption{The minimiser \(\lambda_c(\eps)\) and the boundary \(\psi(\eps)\), rounded to eight decimals (Section~\ref{sec:numerics}).}
\label{tab:values}
\end{table}

\section{The classical planted XOR}\label{sec:classical}

\subsection{The model and the odds}\label{sec:clmodel}

We use the definitions of~\cite[Sec.~IX\,A]{kvkl} with unit noise width. The tree \(\cT_t\), the heights and the children are as in Section~\ref{sec:model}. The teacher draws the leaf bits \(x^*_v\) independent and uniform on \(\{0,1\}\) and puts \(x^*_v:=x^*_{L(v)}\oplus x^*_{R(v)}\) at every internal node \(v\). Every node \(v\), the leaves included, is observed as \(y_v=\eps_*s^*_v+\eta_v\), where \(s^*_v:=s_{x^*_v}\) and the \(\eta_v\) are independent standard Gaussians, independent of the bits. The value to be inferred is \(Z_*:=s^*_{\mathrm{root}}\), and the record is \(\mathcal R_t:=\sigma(y_v:v\in\cT_t)\). The student uses the same model with \(\eps\) in place of \(\eps_*\). Since \(\exp(-(y-\eps s)^2/2)\) is proportional to \(\eu^{\eps sy}\) for \(s\in\{\pm1\}\), her posterior of the leaf bits is proportional to \(\prod_v\eu^{\eps s_{x_v}y_v}\), where \(x_v\) is the bit at \(v\) computed from the leaf bits by the XOR rule. We define \(p_t\), \(o_t:=p_t/(1-p_t)\), \(\MSEM_t\), \(\MSE_t\) and \(\delta Z^2_t\) as in Section~\ref{sec:model}, by~\eqref{eq:order}, and \(\mathrm{MMSE}_t:=\E[(Z_*-\E[Z_*\mid\mathcal R_t])^2]\). As there, the student's posterior mean \(Z_*(1-2p_t)\) is \(\mathcal R_t\)-measurable, so
\begin{equation}\label{eq:clmmse}
\MSEM_t\ge\mathrm{MMSE}_t\qquad\text{for every }\eps>0 .
\end{equation}

\begin{lemma}\label{lem:clmodel}
Consider \(\cT_t\).
\begin{enumerate}
\item[(i)] For a node \(v\) and \(x\in\{0,1\}\), let \(W_v(x)\) be the sum, over the configurations of the leaf bits below \(v\) whose XOR at \(v\) is \(x\), of \(\prod_u\eu^{\eps s_{x_u}y_u}\), the product over the nodes \(u\) of the subtree of \(v\). Then \(W_v(x)=\eu^{\eps s_xy_v}\) at a leaf,
\[
W_v(x)=\eu^{\eps s_xy_v}\sum_{a\oplus c=x}W_{L(v)}(a)\,W_{R(v)}(c)
\]
at an internal node, and the student's posterior of the root bit is \(W_{\mathrm{root}}\), normalised.
\item[(ii)] Let \(o_v:=W_v(\bar x^*_v)/W_v(x^*_v)\), \(\eta'_v:=-s^*_v\eta_v\) and \(\xi_v:=2\eps(\eta'_v-\eps_*)\). Then \(o_v=\eu^{\xi_v}\) at a leaf and
\begin{equation}\label{eq:clrec}
o_v=\eu^{\xi_v}F\bigl(o_{L(v)},o_{R(v)}\bigr),\qquad F(a,b):=\frac{a+b}{1+ab},
\end{equation}
at an internal node; and \(o_t=o_{\mathrm{root}}\).
\item[(iii)] The variables \(\eta'_v\), \(v\in\cT_t\), are independent standard Gaussians, and the family is independent of the bits. Hence the labels \(\xi_v\) are independent with law \(N(-2\eps\eps_*,4\eps^2)\); \(o_v\) is a measurable function of the labels of the subtree of \(v\), the same function for all nodes of a given height, and has the law of \(o_{\hgt(v)}\); and functions of the labels of disjoint sets of nodes are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The subtree of \(v\) consists of \(v\) and the subtrees of \(L(v)\) and \(R(v)\); its leaves are those of the two child subtrees, and \(x_v=x_{L(v)}\oplus x_{R(v)}\). Splitting the sum according to \((x_{L(v)},x_{R(v)})\) gives the recursion. At the root, \(W_{\mathrm{root}}(x)\) is the sum of the unnormalised posterior over the leaf configurations with root bit \(x\).

(ii) Write \(L=L(v)\) and \(R=R(v)\). The pairs \((a,c)\) with \(a\oplus c=x^*_v\) are \((x^*_L,x^*_R)\) and \((\bar x^*_L,\bar x^*_R)\), and those with \(a\oplus c=\bar x^*_v\) are \((\bar x^*_L,x^*_R)\) and \((x^*_L,\bar x^*_R)\). Dividing \(W_v(\bar x^*_v)\) and \(W_v(x^*_v)\) by \(W_L(x^*_L)\,W_R(x^*_R)\) gives \(o_v=\eu^{\eps(s_{\bar x^*_v}-s_{x^*_v})y_v}(o_L+o_R)/(1+o_Lo_R)\), and \(\eps(s_{\bar x^*_v}-s_{x^*_v})y_v=-2\eps s^*_v(\eps_*s^*_v+\eta_v)=\xi_v\). The same computation gives \(o_v=\eu^{\xi_v}\) at a leaf. By~(i), \(o_{\mathrm{root}}=p_t/(1-p_t)=o_t\).

(iii) Conditionally on all bits, the \(\eta_v\) are independent standard Gaussians and the signs \(s^*_v\) are fixed, so the \(\eta'_v=-s^*_v\eta_v\) are independent standard Gaussians; this conditional law does not depend on the bits. The rest follows from~(ii) by induction on the height.
\end{proof}

For \(\theta>0\) we write \(\mcl(\theta):=2\E\,\eu^{\theta\xi_v}=2\eu^{2\theta\eps(\theta\eps-\eps_*)}\). We use three facts about \(F\). For \(a,b>0\),
\begin{equation}\label{eq:Ffacts}
F(a,b)-1=-\frac{(1-a)(1-b)}{1+ab},\qquad F(a,b)\ge\frac{a}{1+ab};
\end{equation}
so \(F(a,b)>1\) if and only if exactly one of \(a\) and \(b\) exceeds \(1\), \(F(a,b)\ge1\) if \(a\ge1\ge b\), and \(F(a,b)\ge a/2\) if \(ab\le1\). For \(\ell_1,\ell_2\in\R\),
\begin{equation}\label{eq:Ftanh}
-\ln F\bigl(\eu^{-\ell_1},\eu^{-\ell_2}\bigr)=2\operatorname{artanh}\bigl(\tanh(\ell_1/2)\tanh(\ell_2/2)\bigr),
\end{equation}
because \(\tanh(\ell/2)=(1-\eu^{-\ell})/(1+\eu^{-\ell})\) and \((1-F(a,b))/(1+F(a,b))=(1-a)(1-b)/((1+a)(1+b))\).

\subsection{Teacher strength below \texorpdfstring{\(\sqrt{2\ln2}\)}{sqrt(2 ln 2)}: density evolution}\label{sec:de}

We use the following theorem of Richardson, Shokrollahi and Urbanke~\cite[p.~630]{rsu}. Inside the quotation the symbols \(\lambda\), \(\rho\), \(\xi\), \(r\), \(\ell\) and \(\Pm_\ell\) have the meanings given there; outside it we call the constant \(\xi\) of the quotation \(\omega\).
\begin{quote}
``Theorem 5 [General Stability Condition]: Assume we are given a degree distribution pair \((\lambda,\rho)\) and a symmetric density \(\Pm_0\). For \(\ell\ge1\) define \(\Pm_\ell:=\Pm_0\otimes\lambda(\Gamma^{-1}(\rho(\Gamma(\Pm_{\ell-1}))))\). Let \(r:=-\ln\bigl(\int_{\R}\Pm_0(x)\eu^{-\frac{x}{2}}\,dx\bigr)\) and assume that \(\int_{\R}\eu^{sx}\,d(\int\Pm_0)(x)<\infty\) for all \(s\) in some neighborhood of zero. [Necessity] If \(\lambda'(0)\rho'(1)>\eu^{r}\) then there exists a constant \(\xi=\xi(\lambda,\rho,\Pm_0)\), \(\xi>0\), such that for all \(\ell\in\N\), \(\Pe(\Pm_\ell)>\xi\).''
\end{quote}
The theorem continues with a sufficiency part, which we do not use. The objects in the quotation are defined in~\cite[pp.~626--628]{rsu}. Messages are log-likelihood ratios of the transmitted bit, oriented so that positive values favour the bit that was sent; \(\gamma(x):=(\operatorname{sgn}x,-\ln\tanh|x/2|)\in\mathrm{GF}(2)\times[0,\infty]\), with the sign written additively~\cite[Eq.~(2)]{rsu}; \(\otimes\) is convolution, so it gives the law of a sum of independent variables, and \(\Gamma\) and \(\Gamma^{-1}\) map the law of a variable \(x\) to the law of \(\gamma(x)\) and back~\cite[Eqs.~(5), (6)]{rsu}; \(\lambda(x)=\sum_{i\ge2}\lambda_ix^{i-1}\) and \(\rho(x)=\sum_{i\ge2}\rho_ix^{i-1}\) act on laws through convolution powers; a density \(f\) is symmetric if \(f(x)=\eu^xf(-x)\)~\cite[Definition~1]{rsu}; and \(\Pe\) of a law is the probability of a negative value plus half the probability of the value \(0\).

We apply the quoted theorem to the degree distribution pair \(\lambda(x)=x\), \(\rho(x)=x^2\) in the notation of the quotation, that is, to the \((2,3)\)-regular ensemble, for which \(\lambda'(0)\rho'(1)=2\), and to \(\Pm_0:=N(2\eps_*^2,4\eps_*^2)\). We write \(\Pm_t\), \(t\ge0\), for the resulting sequence of laws.

\begin{lemma}\label{lem:de}
Let \(\eps_*>0\).
\begin{enumerate}
\item[(i)] The hypotheses of the quoted theorem hold, with \(r=\eps_*^2/2\). Hence \(\lambda'(0)\rho'(1)>\eu^r\) if and only if \(\eps_*<\sqrt{2\ln2}\).
\item[(ii)] For the student with \(\eps=\eps_*\), \(\ell_t:=-\ln o_t\) has the law \(\Pm_t\) for every \(t\ge0\).
\item[(iii)] For the student with \(\eps=\eps_*\), \(\delta Z^2_t=\mathrm{MMSE}_t\ge2\Pe(\Pm_t)\) for every \(t\ge0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \(\Pm_0=N(\mu,2\mu)\) with \(\mu:=2\eps_*^2>0\). Its density \(f\) satisfies \(f(x)/f(-x)=\exp\bigl(((x+\mu)^2-(x-\mu)^2)/(4\mu)\bigr)=\eu^x\), so it is symmetric; it has all exponential moments; and \(\int\Pm_0(x)\eu^{-x/2}\,dx=\eu^{-\mu/2+2\mu/8}=\eu^{-\mu/4}=\eu^{-\eps_*^2/2}\), so \(r=\eps_*^2/2\), and \(2>\eu^{\eps_*^2/2}\) if and only if \(\eps_*<\sqrt{2\ln2}\).

(ii) Write \(\ell_v:=-\ln o_v\). At a leaf, \(\ell_v=-\xi_v\), which has the law \(N(2\eps\eps_*,4\eps^2)=\Pm_0\) at \(\eps=\eps_*\). At an internal node, \eqref{eq:clrec} and~\eqref{eq:Ftanh} give \(\ell_v=-\xi_v+2\operatorname{artanh}\bigl(\tanh(\ell_{L(v)}/2)\tanh(\ell_{R(v)}/2)\bigr)\). For \(a,b\ne0\), \(2\operatorname{artanh}(\tanh(a/2)\tanh(b/2))=\gamma^{-1}(\gamma(a)+\gamma(b))\), since the sign of the product is the sum in \(\mathrm{GF}(2)\) of the signs and \(-\ln(\tanh|a/2|\tanh|b/2|)\) is the sum of the magnitudes. Let \(v\) be the root of \(\cT_t\), \(t\ge1\). By Lemma~\ref{lem:clmodel}(iii) and induction, \(\ell_{L(v)}\) and \(\ell_{R(v)}\) are independent with the law \(\Pm_{t-1}\), and independent of \(\xi_v\). So the law of \(\gamma^{-1}(\gamma(\ell_{L(v)})+\gamma(\ell_{R(v)}))\) is \(\Gamma^{-1}(\Gamma(\Pm_{t-1})^{\otimes2})=\Gamma^{-1}(\rho(\Gamma(\Pm_{t-1})))\), and adding the independent \(-\xi_v\), with law \(\Pm_0\), gives \(\Pm_0\otimes\lambda(\Gamma^{-1}(\rho(\Gamma(\Pm_{t-1}))))=\Pm_t\). All laws here have densities, so the value \(0\), at which the sign is decided by a fair coin, has probability zero.

(iii) At \(\eps=\eps_*\) the student's model is the true one, so her posterior of \(Z_*\) is its conditional law given \(\mathcal R_t\). As in the proof of Theorem~\ref{thm:main}(c), with \(\pi:=\PP(Z_*=1\mid\mathcal R_t)\) we have \(\{p_t,1-p_t\}=\{\pi,1-\pi\}\), so \(\mathrm{MMSE}_t=\E[4\pi(1-\pi)]=4\E[p_t(1-p_t)]=\delta Z^2_t\). The maximum a posteriori estimate of \(Z_*\), with ties broken by a fair coin, errs with conditional probability \(\min(p_t,1-p_t)\) given \(\mathcal R_t\); and it errs if and only if \(\ell_t<0\), or \(\ell_t=0\) and the coin is wrong. Hence \(\E\min(p_t,1-p_t)=\PP(\ell_t<0)+\frac12\PP(\ell_t=0)=\Pe(\Pm_t)\) by~(ii). Since \(p(1-p)=\min(p,1-p)\max(p,1-p)\ge\frac12\min(p,1-p)\), \(\mathrm{MMSE}_t\ge2\Pe(\Pm_t)\).
\end{proof}

\begin{proposition}\label{prop:de}
\begin{enumerate}
\item[(a)] Let \(0<\eps_*<\sqrt{2\ln2}\), let \(\omega>0\) be the constant that the quoted theorem gives for the choices above, and let \(\omega_1:=\min(\omega,\Phi(-\eps_*))\), where \(\Phi\) is the standard Gaussian distribution function. Then for every \(\eps>0\) and \(t\ge0\),
\[
\MSEM_t\ge2\omega_1\qquad\text{and}\qquad\PP\bigl(o_t\ge\sqrt{\omega_1}/2\bigr)\ge\omega_1/4 .
\]
\item[(b)] Let \(\eps_*=0\). Then for every \(\eps>0\) and \(t\ge0\), \(\MSEM_t\ge1\) and \(\PP(o_t\ge1/4)\ge3/16\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \(\Pe(\Pm_0)=\PP(N(2\eps_*^2,4\eps_*^2)<0)=\Phi(-\eps_*)\), and \(\Pe(\Pm_t)>\omega\) for \(t\ge1\) by the quoted theorem and Lemma~\ref{lem:de}(i). Since \(\mathrm{MMSE}_t\) does not depend on \(\eps\), \eqref{eq:clmmse} and Lemma~\ref{lem:de}(iii), applied to the student with strength \(\eps_*\), give \(\MSEM_t\ge\mathrm{MMSE}_t\ge2\Pe(\Pm_t)\ge2\omega_1\) for every \(\eps\). So \(\E[p_t^2]\ge\omega_1/2\) by~\eqref{eq:order}. As \(p_t\le1\), \(\E[p_t^2]\le a^2+\PP(p_t\ge a)\) for \(a\in(0,1)\); with \(a:=\sqrt{\omega_1}/2\) this gives \(\PP(p_t\ge a)\ge\omega_1/4\), and \(o_t\ge p_t\).

(b) The record is then independent of the bits, and \(Z_*\) is uniform on \(\{\pm1\}\), since \(x^*_{\mathrm{root}}\) is the XOR of the uniform leaf bits. So \(\mathrm{MMSE}_t=\operatorname{Var}(Z_*)=1\), and \(\E[p_t^2]\ge1/4\) by~\eqref{eq:clmmse} and~\eqref{eq:order}. Hence \(\PP(p_t\ge1/4)\ge1/4-1/16\), and \(o_t\ge p_t\).
\end{proof}

\begin{remark}\label{rem:de}
The constants of Proposition~\ref{prop:de} depend on \(\eps_*\) only. On the Bayes line \(\eps=\eps_*\), Lemma~\ref{lem:de}(iii) also gives \(\delta Z^2_t=\mathrm{MMSE}_t\ge2\omega_1\) for \(0<\eps_*<\sqrt{2\ln2}\). Proposition~\ref{prop:de} does not reach the region \(W\) of Section~\ref{sec:introclassical}, where \(\eps_*\ge\sqrt{2\ln2}\). For \(\eps_*>\sqrt{2\ln2}\) the Bayes-optimal student learns, by Theorem~\ref{thm:clB}(a) at \(\eps=\eps_*\), where \(\psicl(\eps_*)=\sqrt{2\ln2}\); so \(\mathrm{MMSE}_t\to0\), and~\eqref{eq:clmmse} gives nothing. At \(\eps_*=\sqrt{2\ln2}\) the Bayes point lies on the curve, and the quoted theorem does not apply either.
\end{remark}

\subsection{Student strength below \texorpdfstring{\(\sqrt{\ln2/2}\)}{sqrt(ln 2/2)}: a thinned polymer}\label{sec:polymer}

Throughout this subsection \(\eps\in(0,\sqrt{\ln2/2})\) and \(\eps_*\in(0,\eps+\ln2/(2\eps))\) are fixed, and \(\oh:=\min(o,1)\). We use the following constants, chosen in this order.
\begin{enumerate}
\item \(\mcl(1)=2\eu^{2\eps(\eps-\eps_*)}>1\), because \(\ln\mcl(1)=2\eps\bigl(\eps+\ln2/(2\eps)-\eps_*\bigr)>0\).
\item \(\alpha:=\bigl(1+\min(2,\ln2/(2\eps^2))\bigr)/2\). Since \(2\eps^2<\ln2\), \(\alpha\) is the midpoint of \(1\) and a number larger than \(1\), so \(1<\alpha<\min(2,\ln2/(2\eps^2))\); in particular \(\alpha\in(1,2)\) and \(2\alpha\eps^2<\ln2\).
\item \(a_\alpha:=2^{1-\alpha}\eu^{2\alpha(\alpha-1)\eps^2}\). Then \(\ln a_\alpha=(\alpha-1)(2\alpha\eps^2-\ln2)<0\), so \(a_\alpha<1\).
\item \(\chi_0\in(0,1/2]\) such that \(\bar\rho:=a_\alpha(1-\chi_0)^{1-\alpha}<1\) and \(\mcl(1)(1-\chi_0)>1\), which exists since \(a_\alpha<1<\mcl(1)\); then \(\tau_0\in(0,1)\) such that \(\bar g:=\mcl(1)(1-\chi_0)/(1+\tau_0)>1\).
\item \(\bar b:=\alpha\,\eu^{2\alpha(\alpha-1)\eps^2}\bigl(2(1-\chi_0)\bigr)^{-\alpha}\), \(\bar C:=\bar b/\bigl((1-\bar\rho)(1-\bar g^{1-\alpha})\bigr)\), \(\bar\lambda:=\max(\bar\rho,\bar g^{1-\alpha})<1\), and \(m_0:=\min\bigl(1,(4\bar C)^{-1/(\alpha-1)}\bigr)\in(0,1]\).
\item \(\tau:=\chi:=\frac12\min(\tau_0,\chi_0,m_0/4)\). So \(\tau\le\tau_0\), \(\chi\le\chi_0\), and \(\tau,\chi<m_0/4\le1/4\).
\item For \(z\in(0,1]\), \(N(z)\) is the least integer \(N\ge1\) such that \(\bar g^sz\ge m_0\) and \(z^{1-\alpha}s\bar\lambda^s\le\bar C\) for every integer \(s\ge N\). It exists because \(\bar g>1\) and \(s\bar\lambda^s\to0\), and it is nonincreasing in \(z\) because \(1-\alpha<0\).
\end{enumerate}
The constants of items~1--5 do not depend on \(\tau\) and \(\chi\); in particular \(m_0\) is fixed before \(\tau\) and \(\chi\) are chosen.

For a node \(v\) let \(A_v:=\eu^{\xi_v}/(1+\tau)\) and \(\kappa_v:=\one[o_v\le\tau]\), and put \(\pi_n:=\PP(o_n\le\tau)\). If \(A\) has the law of the \(A_v\), then
\[
\E A=\frac{\mcl(1)}{2(1+\tau)},\qquad\frac{\E A^\alpha}{(\E A)^\alpha}=\frac{\E\,\eu^{\alpha\xi_v}}{(\E\,\eu^{\xi_v})^\alpha}=\eu^{2\alpha(\alpha-1)\eps^2},\qquad\frac{2\E A^\alpha}{(2\E A)^\alpha}=a_\alpha .
\]
As in Section~\ref{sec:impossible}, but with \((\tau,\chi)\) in place of \((\delta,\eta)\), a height \(n\) is \emph{good} if \(\pi_n\ge1-\chi\) and \emph{bad} otherwise, that is, if \(\PP(o_n>\tau)>\chi\). By Lemma~\ref{lem:clmodel}(iii) this depends only on the law of \(o_n\), so it is a deterministic property of \(n\).

\begin{lemma}[One step]\label{lem:clstep}
For every internal node \(v\), with \(L=L(v)\) and \(R=R(v)\),
\[
\oh_v\ge\min\bigl(1,A_v(\oh_L\kappa_R+\oh_R\kappa_L)\bigr).
\]
\end{lemma}

\begin{proof}
If \(\kappa_L=\kappa_R=0\), the right-hand side is \(0\). If \(\kappa_L=\kappa_R=1\), then \(o_L,o_R\le\tau<1\), so \(\oh_L=o_L\), \(\oh_R=o_R\) and \(F(o_L,o_R)\ge(o_L+o_R)/(1+\tau^2)\ge(\oh_L+\oh_R)/(1+\tau)\). Let \(\kappa_R=1\) and \(\kappa_L=0\); the other case is symmetric. If \(o_L\le1\), then \(F(o_L,o_R)\ge o_L/(1+o_Lo_R)\ge\oh_L/(1+\tau)\) by~\eqref{eq:Ffacts}; if \(o_L>1\), then \(F(o_L,o_R)\ge1\ge\oh_L/(1+\tau)\), since \(o_L\ge1\ge o_R\). In all cases \(o_v=\eu^{\xi_v}F(o_L,o_R)\ge A_v(\oh_L\kappa_R+\oh_R\kappa_L)\), and \(\oh_v=\min(o_v,1)\).
\end{proof}

In the bound through the child \(L\), the condition is on its sibling \(R\), whose subtree is disjoint from that of \(L\). This is what makes the moments in Lemma~\ref{lem:clmoments} factor.

\begin{lemma}[Truncated linear comparison]\label{lem:clcompare}
Fix integers \(0\le t_0<T\) and a number \(\beta\in(0,1]\), and work in \(\cT_T\). For the nodes \(u\) of height \(t_0\) put \(Y_u:=\tilde Y_u:=\beta\oh_u\), and for the nodes \(v\) with \(t_0<\hgt(v)\le T\) put, with \(L=L(v)\) and \(R=R(v)\),
\[
\tilde Y_v:=A_v(\tilde Y_L\kappa_R+\tilde Y_R\kappa_L),\qquad Y_v:=\min\bigl(1,A_v(Y_L\kappa_R+Y_R\kappa_L)\bigr),\qquad\Delta_v:=\tilde Y_v-Y_v .
\]
Then, for every node \(v\) with \(t_0\le\hgt(v)\le T\):
\begin{enumerate}
\item[(a)] \(0\le Y_v\le\oh_v\);
\item[(b)] \(Y_v\le\tilde Y_v\);
\item[(c)] \(\Delta_v=0\) if \(\hgt(v)=t_0\), and \(\Delta_v\le A_v(\Delta_L\kappa_R+\Delta_R\kappa_L)+\tilde Y_v^\alpha\) if \(\hgt(v)>t_0\);
\item[(d)] \(\tilde Y_v\), \(Y_v\) and \(\Delta_v\) are measurable functions of the labels of the subtree of \(v\), the same functions for all nodes of a given height.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At height \(t_0\), \(0\le\beta\oh\le\oh\). Since \(y\mapsto\min(1,A_vy)\) is nondecreasing, induction and Lemma~\ref{lem:clstep} give \(0\le Y_v\le\min(1,A_v(\oh_L\kappa_R+\oh_R\kappa_L))\le\oh_v\). (b) \(\min(1,y)\le y\), and induction. (c) For \(y\ge0\), \(\min(1,y)\ge y-y^\alpha\): if \(y\le1\) this is clear, and if \(y>1\) the right-hand side is negative. Let \(Y'_v:=A_v(Y_L\kappa_R+Y_R\kappa_L)\); by~(b) for the children, \(0\le Y'_v\le\tilde Y_v\). So \(Y_v=\min(1,Y'_v)\ge Y'_v-(Y'_v)^\alpha\ge Y'_v-\tilde Y_v^\alpha\), and \(\Delta_v\le\tilde Y_v-Y'_v+\tilde Y_v^\alpha=A_v(\Delta_L\kappa_R+\Delta_R\kappa_L)+\tilde Y_v^\alpha\). (d) \(\kappa_L\) and \(\kappa_R\) are functions of the labels of the subtrees of the children, by Lemma~\ref{lem:clmodel}(iii), and \(\beta\) is a number; induction.
\end{proof}

\begin{lemma}[Moments]\label{lem:clmoments}
In the setting of Lemma~\ref{lem:clcompare}, let \(M_n:=\E\tilde Y_v\), \(V_n:=\E\tilde Y_v^\alpha\) and \(\mathcal D_n:=\E\Delta_v\) for a node \(v\) of height \(n\), \(t_0\le n\le T\). These are well defined and finite, and:
\begin{enumerate}
\item[(i)] \(M_{n+1}=2\E A\,\pi_nM_n\) for \(t_0\le n<T\);
\item[(ii)] \(V_{n+1}\le\E A^\alpha\,(2\pi_nV_n+\alpha M_n^\alpha)\) for \(t_0\le n<T\);
\item[(iii)] \(\mathcal D_{t_0}=0\), and \(\mathcal D_{n+1}\le2\E A\,\pi_n\mathcal D_n+V_{n+1}\) for \(t_0\le n<T\);
\item[(iv)] if \(\pi_n\ge1-\chi_0\) for \(t_0\le n\le T-1\), then, with \(s:=T-t_0\),
\[
\mathcal D_T\le M_T^\alpha\bigl(\bar C+(\E\oh_{t_0})^{1-\alpha}\,s\bar\lambda^s\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:clcompare}(d) and Lemma~\ref{lem:clmodel}(iii), the law of \((\tilde Y_v,Y_v,\Delta_v)\) depends only on the height of \(v\). Let \(v\) have height \(n+1\), \(L=L(v)\) and \(R=R(v)\). The label \(\xi_v\), the labels of the subtree of \(L\) and the labels of the subtree of \(R\) are independent; \(A_v\) is a function of the first, \((\tilde Y_L,\kappa_L,\Delta_L)\) of the second and \((\tilde Y_R,\kappa_R,\Delta_R)\) of the third. Moreover \(\tilde Y_L\) and \(\tilde Y_R\) have the law of \(\tilde Y\) at height \(n\), and \(\E\kappa_L=\E\kappa_R=\pi_n\). All moments below are finite, by induction on the height, since \(\tilde Y\le1\) at height \(t_0\) and \(A\) has all moments.

(i) \(\E[A_v\tilde Y_L\kappa_R]=\E A\cdot M_n\cdot\pi_n\), and the same holds for \(\E[A_v\tilde Y_R\kappa_L]\).

(ii) For \(\alpha\in[1,2]\) and \(a,b\ge0\), \((a+b)^\alpha\le a^\alpha+\alpha a^{\alpha-1}b+b^\alpha\). For \(a=0\) this is clear; otherwise divide by \(a^\alpha\). The function \(f(x):=1+\alpha x+x^\alpha-(1+x)^\alpha\) has \(f(0)=0\) and \(f'(x)=\alpha\bigl(1+x^{\alpha-1}-(1+x)^{\alpha-1}\bigr)\ge0\) for \(x\ge0\), because \((1+x)^q\le1+x^q\) for \(q\in[0,1]\). Apply this with \(a:=\tilde Y_L\kappa_R\) and \(b:=\tilde Y_R\kappa_L\). Since \(\kappa\in\{0,1\}\) and \(\alpha>1\), \(a^\alpha=\tilde Y_L^\alpha\kappa_R\) and \(a^{\alpha-1}b=(\tilde Y_L^{\alpha-1}\kappa_L)(\tilde Y_R\kappa_R)\), so
\[
\tilde Y_v^\alpha\le A_v^\alpha\bigl(\tilde Y_L^\alpha\kappa_R+\alpha\,(\tilde Y_L^{\alpha-1}\kappa_L)(\tilde Y_R\kappa_R)+\tilde Y_R^\alpha\kappa_L\bigr).
\]
By the independence of the three families, \(\E[A_v^\alpha\tilde Y_L^\alpha\kappa_R]=\E A^\alpha\,V_n\pi_n\), the same holds for the last term, and
\[
\E\bigl[A_v^\alpha(\tilde Y_L^{\alpha-1}\kappa_L)(\tilde Y_R\kappa_R)\bigr]=\E A^\alpha\,\E[\tilde Y_L^{\alpha-1}\kappa_L]\,\E[\tilde Y_R\kappa_R]\le\E A^\alpha\,M_n^{\alpha-1}M_n,
\]
by \(\kappa\le1\) and Jensen's inequality for the concave function \(y\mapsto y^{\alpha-1}\). Summing gives~(ii).

(iii) \(\Delta=0\) at height \(t_0\); take expectations in Lemma~\ref{lem:clcompare}(c), as in~(i).

(iv) By~(i), \(M_n=M_{t_0}\prod_{j=t_0}^{n-1}2\E A\,\pi_j>0\), since \(M_{t_0}=\beta\E\oh_{t_0}>0\). Let \(r_n:=V_n/M_n^\alpha\). By~(i) and~(ii),
\[
r_{n+1}\le\frac{2\E A^\alpha\,\pi_n}{(2\E A\,\pi_n)^\alpha}\,r_n+\frac{\alpha\E A^\alpha}{(2\E A\,\pi_n)^\alpha}=a_\alpha\pi_n^{1-\alpha}\,r_n+\alpha\,\eu^{2\alpha(\alpha-1)\eps^2}(2\pi_n)^{-\alpha}\le\bar\rho\,r_n+\bar b,
\]
using \(\pi_n\ge1-\chi_0\) and \(1-\alpha<0\). Hence \(r_n\le\bar\rho^{\,n-t_0}r_{t_0}+\bar b/(1-\bar\rho)\) for \(t_0\le n\le T\). Moreover \(2\E A\,\pi_j\ge\mcl(1)(1-\chi_0)/(1+\tau)\ge\bar g\) for \(t_0\le j<T\), since \(\tau\le\tau_0\); so \(M_n\le M_T\bar g^{-(T-n)}\). Unrolling~(iii) from \(\mathcal D_{t_0}=0\) and using~(i),
\[
\begin{aligned}
\mathcal D_T&\le\sum_{n=t_0+1}^{T}\Bigl(\prod_{j=n}^{T-1}2\E A\,\pi_j\Bigr)V_n=\sum_{n=t_0+1}^{T}\frac{M_T}{M_n}V_n=M_T\sum_{n=t_0+1}^{T}r_nM_n^{\alpha-1}\\
&\le M_T^\alpha\sum_{n=t_0+1}^{T}\Bigl(\bar\rho^{\,n-t_0}r_{t_0}+\frac{\bar b}{1-\bar\rho}\Bigr)\bar g^{(1-\alpha)(T-n)}.
\end{aligned}
\]
The terms with \(\bar b\) sum to at most \(\bar b/((1-\bar\rho)(1-\bar g^{1-\alpha}))=\bar C\). In the other terms, \(\bar\rho^{\,n-t_0}\bar g^{(1-\alpha)(T-n)}\le\bar\lambda^{(n-t_0)+(T-n)}=\bar\lambda^s\), and there are \(s\) of them. Finally \(V_{t_0}=\beta^\alpha\E\oh_{t_0}^\alpha\le\beta^\alpha\E\oh_{t_0}\), because \(\oh\le1\le\alpha\), and \(M_{t_0}=\beta\E\oh_{t_0}\); so \(r_{t_0}\le(\E\oh_{t_0})^{1-\alpha}\).
\end{proof}

The hypotheses enter here: \(a_\alpha<1\), that is, \(\eps<\sqrt{\ln2/2}\), makes \(\bar\rho<1\), and \(\mcl(1)>1\), that is, \(\eps_*<\eps+\ln2/(2\eps)\), makes \(\bar g>1\).

\begin{lemma}[Window]\label{lem:clwindow}
Let \(t_0\ge0\) and \(s\ge N(\E\oh_{t_0})\) be integers, let \(T:=t_0+s\), and suppose that the heights \(t_0,\dots,T-1\) are good. Then \(\PP(o_T\ge m_0/4)\ge m_0/4\). In particular \(\PP(o_T>\tau)>\chi\): the height \(T\) is bad.
\end{lemma}

\begin{proof}
Good heights have \(\pi_n\ge1-\chi\ge1-\chi_0\), so Lemma~\ref{lem:clmoments}(iv) applies. Let \(\Pi:=\prod_{j=t_0}^{T-1}2\E A\,\pi_j\) and \(\beta:=m_0/(\E\oh_{t_0}\,\Pi)\). As \(\Pi\ge\bar g^s\) and \(\bar g^s\,\E\oh_{t_0}\ge m_0\) by the definition of \(N\), \(\beta\in(0,1]\), and \(M_T=\beta\,\E\oh_{t_0}\,\Pi=m_0\) by Lemma~\ref{lem:clmoments}(i). By Lemma~\ref{lem:clmoments}(iv) and the definition of \(N\), \(\mathcal D_T\le2\bar Cm_0^\alpha\le m_0/2\), because \(m_0^{\alpha-1}\bar C\le1/4\) by the choice of \(m_0\). Let \(v\) be the root of \(\cT_T\). Then \(\E Y_v=M_T-\mathcal D_T\ge m_0/2\), and \(0\le Y_v\le\oh_v\le1\) by Lemma~\ref{lem:clcompare}(a), so \(m_0/2\le\E Y_v\le m_0/4+\PP(Y_v\ge m_0/4)\). Hence \(\PP(\oh_v\ge m_0/4)\ge m_0/4\); as \(m_0/4<1\) and \(o_v\) has the law of \(o_T\), \(\PP(o_T\ge m_0/4)\ge m_0/4\). Finally \(\tau<m_0/4\) and \(\chi<m_0/4\), so \(\PP(o_T>\tau)\ge m_0/4>\chi\).
\end{proof}

No constant in Lemmas~\ref{lem:clmoments} and~\ref{lem:clwindow} depends on \(t_0\), on \(T\), or on the values \(\pi_n\) beyond the bound \(\pi_n\ge1-\chi_0\), and \(N(z)\) depends only on \(z\) and the constants of items~1--5.

\begin{lemma}[Lower tails]\label{lem:cltails}
Let \(K:=2\eps\eps_*\) and \(q:=(1/2-\Phi(-\eps_*))/2\in(0,1/4)\).
\begin{enumerate}
\item[(a)] \(\PP(o_n>1)\le1/2+\Phi(-\eps_*)\) for every \(n\ge0\).
\item[(b)] For all integers \(n,r\ge0\) and every \(x\in(0,1]\), \(\PP\bigl(o_{n+r}\ge(\eu^{-K}/2)^rx\bigr)\ge q^r\,\PP(o_n\ge x)\).
\item[(c)] If \(n\) is bad, then \(\E\oh_{n+1}\ge z_1:=q\chi\eu^{-K}\tau/2\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \(\PP(o_0>1)=\PP(\xi_v>0)=\PP(\eta'_v>\eps_*)=\Phi(-\eps_*)\). For \(n\ge1\), let \(v\) be the root of \(\cT_n\). If \(\xi_v\le0\) and \(F(o_{L(v)},o_{R(v)})\le1\), then \(o_v\le1\). By~\eqref{eq:Ffacts}, \(F>1\) requires exactly one of the two child odds, which are independent with the law of \(o_{n-1}\), to exceed \(1\); with \(b:=\PP(o_{n-1}>1)\) this has probability \(2b(1-b)\le1/2\). So \(\PP(o_n>1)\le\Phi(-\eps_*)+1/2\).

(b) By induction on \(r\) it suffices to take \(r=1\), since the thresholds stay in \((0,1]\). Let \(v\) be the root of \(\cT_{n+1}\), \(L=L(v)\) and \(R=R(v)\). On \(\{o_L\ge x,\ o_R\le1\}\), \(F(o_L,o_R)\ge x/2\) by~\eqref{eq:Ffacts}: if \(o_L\le1\), then \(o_Lo_R\le1\) and \(F\ge o_L/2\); if \(o_L>1\), then \(F\ge1\). So \(o_v\ge\eu^{-K}x/2\) on \(\{\xi_v\ge-K,\ o_L\ge x,\ o_R\le1\}\). The three events are independent by Lemma~\ref{lem:clmodel}(iii); the first has probability \(1/2\), since the median of \(\xi_v\) is \(-K\), the second has probability \(\PP(o_n\ge x)\), and the third has probability at least \(1/2-\Phi(-\eps_*)=2q\) by~(a).

(c) By~(b) with \(r=1\) and \(x=\tau\), \(\PP(o_{n+1}\ge\eu^{-K}\tau/2)\ge q\,\PP(o_n\ge\tau)\ge q\chi\), and \(\oh_{n+1}\ge\eu^{-K}\tau/2\) on this event.
\end{proof}

\begin{proposition}\label{prop:polymer}
Let \(\eps\in(0,\sqrt{\ln2/2})\) and \(\eps_*\in(0,\eps+\ln2/(2\eps))\). There are \(c\in(0,1)\) and \(\rho>0\), depending only on \(\eps\) and \(\eps_*\), such that \(\PP(o_t\ge c)\ge\rho\) for every \(t\ge0\).
\end{proposition}

\begin{proof}
Let \(z_0:=\E\oh_0>0\), \(z_{\min}:=\min(z_0,z_1)\) and \(S:=N(z_{\min})\). Call a height \(t_1\ge0\) a \emph{start} if \(t_1=0\) or \(t_1-1\) is bad. At a start, \(\E\oh_{t_1}\ge z_{\min}\) by Lemma~\ref{lem:cltails}(c), so \(N(\E\oh_{t_1})\le S\).

Every run of consecutive good heights that begins at a start has length at most \(S\). Indeed, if \(t_1\) is a start and the heights \(t_1,\dots,t_1+S\) are all good, then Lemma~\ref{lem:clwindow} with \(t_0=t_1\) and \(s=S\ge N(\E\oh_{t_1})\) shows that \(t_1+S\) is bad, a contradiction. Every maximal run of good heights begins at a start, since its first element is \(0\) or follows a bad height.

Fix \(t\ge0\). Suppose first that some height \(n\le t\) is bad, and let \(n\) be the largest one. The heights \(n+1,\dots,t\), if any, are good and lie in a maximal run of good heights that begins at the start \(n+1\); so \(t-n\le S\), and Lemma~\ref{lem:cltails}(b) with \(x=\tau\) gives
\[
\PP\bigl(o_t\ge(\eu^{-K}/2)^{t-n}\tau\bigr)\ge q^{t-n}\,\PP(o_n\ge\tau)\ge q^{t-n}\chi .
\]
Otherwise the heights \(0,\dots,t\) are good and lie in a maximal run that begins at the start \(0\); so \(t+1\le S\), and Lemma~\ref{lem:cltails}(b) with \(n=0\) and \(x=\eu^{-K}\) gives \(\PP\bigl(o_t\ge(\eu^{-K}/2)^t\eu^{-K}\bigr)\ge q^t\,\PP(o_0\ge\eu^{-K})=q^t/2\), since \(o_0=\eu^{\xi}\) for a label \(\xi\) with median \(-K\). As \(\eu^{-K}/2<1\) and \(q<1\), the proposition holds with \(c:=(\eu^{-K}/2)^S\min(\tau,\eu^{-K})\) and \(\rho:=q^S\min(\chi,1/2)\).
\end{proof}

The constants were chosen in the order \(\alpha\); \(\chi_0,\tau_0\); \(\bar\rho,\bar g,\bar b,\bar C,\bar\lambda,m_0\); \(\tau,\chi\); \(z_0,z_1\); \(S\); \(c,\rho\), each from \(\eps\), \(\eps_*\) and the earlier ones, and none depends on \(t\).

\begin{remark}[Comparison with Section~\ref{sec:impossible}]\label{rem:clcompare}
The branching random walk of Section~\ref{sec:impossible} does not apply to~\eqref{eq:clrec}, for two reasons. To reproduce the factor \(2\) in \(\mcl\), both children must be path children, and the lower bound through each of them requires the other to be confident, which correlates the two branches. And for \(\eps<\sqrt{\ln2/2}\) and \(\eps_*\) just below the curve, \(\mcl(\theta)\) is smaller than \(1\) at \(\theta=\sqrt{\ln2/2}\,/\eps>1\), whereas Lemma~\ref{lem:perturb} needs the intensity transform to exceed \(1\) at every \(\theta\ge0\) (Remark~\ref{rem:minimiser}). Section~\ref{sec:polymer} avoids both. A path child is counted only when its sibling is confident, so the conditions sit in disjoint subtrees and the moments factor (Lemma~\ref{lem:clmoments}). And instead of \(\mcl(\theta)>1\) for every \(\theta\), it uses \(\mcl(1)>1\), which makes \(\bar g>1\), together with \(a_\alpha=\mcl(\alpha)/\mcl(1)^\alpha<1\) for some \(\alpha\in(1,2)\), which makes \(\bar\rho<1\) and so controls the normalised \(\alpha\)-th moment \(V_n/M_n^\alpha\); such an \(\alpha\) exists if and only if \(\eps<\sqrt{\ln2/2}\). This condition cannot be dropped from the argument: if \(\eps>\sqrt{\ln2/2}\) and \(\sqrt{2\ln2}<\eps_*<\eps+\ln2/(2\eps)\), then \(\mcl(1)>1\), but the student learns by Theorem~\ref{thm:clB}(a).
\end{remark}

\subsection{Proofs of Theorems~\ref{thm:clA} and~\ref{thm:clB}}\label{sec:clproofs}

\emph{The boundary.} With \(u:=\lambda\eps\in(0,\eps]\), the bracket in~\eqref{eq:psicl} is \(u+\ln2/(2u)\), which decreases on \((0,\sqrt{\ln2/2}]\), increases on \([\sqrt{\ln2/2},\infty)\) and equals \(\sqrt{2\ln2}\) at \(u=\sqrt{\ln2/2}\). So the minimum over \(\lambda\in(0,1]\) is attained at \(\lcl(\eps)=\min(1,\sqrt{\ln2/2}\,/\eps)\) and equals the right-hand side of~\eqref{eq:psicl}.

\begin{proof}[Proof of Theorem~\ref{thm:clA}]
If \(\eps_*=0\), Proposition~\ref{prop:de}(b) applies, with \(c=1/4\) and \(\rho=3/16\). If \(0<\eps_*<\sqrt{2\ln2}\), Proposition~\ref{prop:de}(a) applies for every \(\eps>0\), with \(c=\sqrt{\omega_1}/2\) and \(\rho=\omega_1/4\), which depend on \(\eps_*\) only. If \(\eps_*\ge\sqrt{2\ln2}\), then \(\psicl(\eps)>\eps_*\ge\sqrt{2\ln2}\), so \(\eps<\sqrt{\ln2/2}\) and \(\eps_*<\psicl(\eps)=\eps+\ln2/(2\eps)\) by~\eqref{eq:psicl}, and Proposition~\ref{prop:polymer} applies. In each case \(c\in(0,1)\). Since \(p=o/(1+o)\) is increasing in \(o\), \eqref{eq:order} gives \(\MSEM_t=4\E[p_t^2]\ge4\rho(c/(1+c))^2\), and \(\MSE_t=4\E[p_t]\ge\MSEM_t\) because \(p_t\le1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clB}]
(a) Let \(\lambda\in(0,1]\). By~\eqref{eq:clrec} and Lemma~\ref{lem:clmodel}(iii), \(o_{t+1}\le\eu^{\xi}(o_L+o_R)\), where \(o_L\) and \(o_R\) are independent copies of \(o_t\) and \(\xi\) is a label independent of them. So \((x+y)^\lambda\le x^\lambda+y^\lambda\) gives \(\E\,o_{t+1}^\lambda\le2\E\,\eu^{\lambda\xi}\,\E\,o_t^\lambda=\mcl(\lambda)\,\E\,o_t^\lambda\). As \(\E\,o_0^\lambda=\E\,\eu^{\lambda\xi}=\mcl(\lambda)/2\), we get \(\E\,o_t^\lambda\le\mcl(\lambda)^{t+1}/2\). As in the proof of Proposition~\ref{prop:moments}, \(p_t^2\le p_t\le\min(o_t,1)\le o_t^\lambda\) and \(p_t(1-p_t)\le p_t\), so \(\MSEM_t,\MSE_t,\delta Z^2_t\le4\E\,o_t^\lambda\le2\mcl(\lambda)^{t+1}\). Finally \(\ln\mcl(\lambda)=2\lambda\eps\bigl(\lambda\eps+\ln2/(2\lambda\eps)-\eps_*\bigr)\), so \(\ln\mcl(\lcl)=-2\lcl\eps\,(\eps_*-\psicl(\eps))\).

(b) This is the second statement of Theorem~\ref{thm:clA}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\subsection{The student's variance below the boundary}\label{sec:variance}

Off the Bayes line, Theorem~\ref{thm:main}(b) gives no lower bound on \(\delta Z^2_t\). Since \(4p(1-p)=4o/(1+o)^2\) is at most \(\min(1,4\eu^{-|\ln o|})\), and at least \(2/(1+\eu^M)\) when \(|\ln o|\le M\), we have, for every \(M>0\) and \(t\ge0\),
\[
\frac{2}{1+\eu^M}\,\PP\bigl(|\ln o_t|\le M\bigr)\le\delta Z^2_t\le\PP\bigl(|\ln o_t|\le M\bigr)+4\eu^{-M}.
\]
Hence \(\inf_t\delta Z^2_t>0\) if and only if \(\inf_t\PP(|\ln o_t|\le M)>0\) for some \(M\); in particular, tightness of the laws of \(\ln o_t\), \(t\ge0\), would suffice. Theorem~\ref{thm:main}(b) bounds below the masses of the half-lines \(\{\ln o_t\ge\ln c\}\) and, for \(t\ge1\), \(\{\ln o_t\le-\ln c\}\), but not the mass of the window between them: it does not exclude laws of \(\ln o_t\) that put their mass near \(-\infty\) (confidently right) and near \(+\infty\) (confidently wrong) with little in between. The method of Section~\ref{sec:impossible} bounds only \(\min(o,1)\) from below, along a single path. An upper bound on \(o_v\) is of a different nature: in the first case of~\eqref{eq:recursion}, \(o_v\le\eu^{\xi_v}\max(o_{L(v)},o_{R(v)})\) needs control of both children, and in the second case, \(o_v\le\eu^{\xi_v}/((1-w_c(v))\,o_{s(v)})\) needs a sibling that is not small, which Theorem~\ref{thm:main}(b) provides only with probability \(\rho'\). We do not know how to exclude such split laws, so off the Bayes line we cannot exclude that \(\delta Z^2_t\to0\) along a subsequence below the boundary. On the Bayes line \(\delta Z^2_t=\MSEM_t\) has a positive limit (Theorem~\ref{thm:main}(c)).

\subsection{Numerical checks}\label{sec:numerics}

The ancillary script \texttt{pei-2026-planted-xor-tree-check.py} (Python~3 with the mpmath library) performs three checks and one illustration.
\begin{enumerate}
\item It computes the constants of Theorem~\ref{thm:curve} at 50 significant digits,
\[
\begin{aligned}
\lambda_0&=0.91675305353647881393\ldots,&\qquad c_0&=0.20071746035894149479\ldots,\\
\eps_B&=0.75852761644093213258\ldots,&\qquad \eps_\infty&=0.90051663850054917459\ldots,
\end{aligned}
\]
and checks \(\psi(\eps_B)=\eps_B\) and \(\lambda_c(\eps_B)=1/2\). On sixteen values of \(\eps\) from \(0.01\) to \(10^6\) it checks the bounds of Theorem~\ref{thm:curve}(i), (iii)--(v), the sign of \(\psi'\), and that \(h(\cdot\,;\eps)\) on a grid of step \(10^{-3}\) in \((0,2)\) never falls below \(\psi(\eps)\). It produces Table~\ref{tab:values} and the interval \((\eps_-,\eps_+)=(0.449387601901\ldots,1.792685137597\ldots)\) for \(\eps_*=0.8\).
\item It simulates trees of depth \(2\) (four qubits) by explicit state vectors for the teacher and explicit density matrices for the student, with Haar-random U(1)-symmetric gates and the operators of Section~\ref{sec:model}, sampling all outcomes by the Born rule and assuming neither basis states nor product form. For each gate it compares the teacher's outcome probabilities and kept bit with Lemma~\ref{lem:reduction}(i), and the student's reduced state of the kept qubit with Lemma~\ref{lem:reduction}(ii)--(iii), fed with the labels read off the trajectory. In 200 trees (600 gates, 306 in the first case and 294 in the second; the right output kept at 299 gates, as in Remark~\ref{rem:swap}; both leaf conventions; \((\eps,\eps_*)\in\{(1.2,0.5),(0.6,1.5),(2.5,0.8),(\eps_B,\eps_B)\}\)), computed with 30 significant digits, the teacher always stays in a basis state and obeys the kept-bit rule, the outcome probabilities agree to \(5\cdot10^{-31}\), the off-diagonal entries of the kept qubit's state vanish, and the student's odds agree with~\eqref{eq:recursion} to a relative error below \(10^{-29}\).
\item It evaluates~\eqref{eq:mtilde} for the example after Lemma~\ref{lem:perturb}.
\item As an illustration only, since the proof of Section~\ref{sec:polymer} uses no numerical value, it computes in floating point the constants of Section~\ref{sec:polymer} in the order in which they are chosen there, for one admissible choice of \(\chi_0\) and \(\tau_0\), at the five points \((\eps,\eps_*)=(0.3,1.42)\), \((0.3,1.35)\), \((0.3,1)\), \((0.5,1.15)\) and \((0.1,3.5)\), together with \(N(z)\) for \(z\in\{10^{-2},10^{-4},10^{-8}\}\). At \((\eps,\eps_*)=(0.3,1.42)\), just below \(\psicl(0.3)=1.4552\ldots\), it finds \(\alpha=3/2\), \(a_\alpha\approx0.809\), \(\bar g\approx1.005\), \(\bar C\approx1250\), \(m_0\approx4.0\cdot10^{-8}\) and \(N(10^{-2})=578\). It also checks~\eqref{eq:psicl} against a grid minimum, and that \(a_\alpha\ge1\) for every \(\alpha\) on a grid of \((1,2]\) at \(\eps=0.6\) and \(\eps=1\), which exceed \(\sqrt{\ln2/2}\).
\end{enumerate}

\end{document}